\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.96in,bottom=1.02in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\definecolor{inkblue}{RGB}{29,62,82}
\definecolor{tealpath}{RGB}{16,100,92}
\definecolor{umberpath}{RGB}{140,67,32}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
 bookmarksnumbered=true,bookmarksopen=false,
 pdftitle={Conflict-free matchings and asymptotically optimal acyclic list edge coloring},
 pdfauthor={Qian Peng and Peiwei Wu},
 pdfsubject={Probabilistic combinatorics and graph coloring},
 pdfkeywords={conflict-free matching, acyclic list edge coloring, acyclic total coloring, Berge cycle, partial design}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{corollary}{Corollary}[section]
\numberwithin{equation}{section}
\newcommand{\cH}{\mathcal H}
\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}
\newcommand{\cP}{\mathcal P}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\vac}{\operatorname{vac}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Safe}{\operatorname{Safe}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\newcommand{\dbl}{d_{\mathrm{bl}}}
\newcommand{\Ksq}{K_{\square}}
\title{Conflict-free matchings and asymptotically optimal\\acyclic list edge coloring}
\author{Qian Peng\thanks{Corresponding author.
\href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\qquad Peiwei Wu}
\date{December 10, 2026}
\begin{document}
\maketitle
\begin{abstract}
For every $E>0$ and all sufficiently large $\Delta$, a finite simple graph of maximum degree
$\Delta$ has an acyclic edge coloring from arbitrary lists of $\lfloor(1+E)\Delta\rfloor$
colors. The degree threshold is uniform in the order of the graph and the size of the color
alphabet. The proof uses a random conflict-free matching. Its law bounds the joint probability
that specified assignments are chosen and specified resources remain vacant, even when one
assignment meets several of those resources. An independent inspection of a job certifies
individually safe choices in its original list. Under a summable bound on conflict links, their
density is independent of the maximum conflict rank.

The same estimates give a proper total coloring with $(1+o(1))\Delta$ colors in which every
cycle uses at least four colors in total and at least three on its edges. For fixed $r$ and
bounded pair codegree, $(r-1+o(1))\Delta$ colors suffice to exclude bichromatic Berge cycles
of length at least four. From lists of size $(r-1)\Delta$ one can leave only $o(\Delta)$ edges
uncolored at each vertex. We also obtain joint inclusion and vacancy bounds for dense
high-girth partial designs and give obstructions to extending the coloring argument to
correspondence covers.
\smallskip

\end{abstract}

\section{Introduction}
How many colors does a graph need if every two color classes must induce a forest?
Properness already requires $\Delta$ colors at a vertex of degree $\Delta$. We prove that,
for every fixed $E>0$, arbitrary lists of $\lfloor(1+E)\Delta\rfloor$ colors suffice once
$\Delta$ is large (Theorem~\ref{thm:list}). Cai, Perarnau, Reed and Watts proved the
ordinary bound at girth depending on $E$ and noted that their proof adapts to edge
lists~\cite[Theorem~1]{cprw}. Delcourt, Li and Postle announced the ordinary bound without
a girth assumption in 2023~\cite{dllp}. The additive conjecture $a'(G)\le\Delta+2$
remains open~\cite{fiam,asz}.

Our ordinary-palette proof used two fresh palettes~\cite{pw}. Our subsequent preprints gave
the joint matching law and its total-coloring, Berge-coloring and design
applications~\cite{prejoint}, and proved the arbitrary-list bound by independent inspection
and a count of cycles with two blank edges~\cite{prelist}. Here Theorem~\ref{thm:meta}(c)
extends that inspection to bounded-rank matching hosts in which each assignment serves one
job. A weighted sum of conflict links controls how many choices survive, so the proof can fix
their density before choosing the short-cycle cutoff.

\subsection{Two obstructions to completion}
Consider an uncolored edge $uv$ together with $D-1$ internally disjoint three-edge paths
between its ends. Fix $D\ge2$ and $D\le Q\le2D-2$. On path $i$ give the two end edges a
private color $b_i$. Use each of the remaining $Q-D+1$ colors at least once on the middle
edges, which is possible since $1\le Q-D+1\le D-1$. The colored subgraph is proper and
acyclic. Yet every color available at both ends of $uv$ closes a bichromatic square.
A bound on the blank degree alone would miss this obstruction.

When a square has two opposite blank edges, its other two edges may already carry the same
color. To count such squares we need the probability of specified assignments and vacancies
\emph{together}. In the edge-list host each assignment covers just one edge job. In a design,
one block can cover several prescribed resources, even when their incidence neighborhood is
a tree. Conditioning on the times of the shared assignments restores the separation needed
for the joint bound. For graph lists the remaining difficulty is to certify usable colors
before the cutoff $g$ is chosen. A certificate excluding all raw proposals pays for a
calendar of size $K\ge\exp(c\,2^g)$ and gives a density bound of at most $\exp(-c'K)$.
The geometric tail in the completion argument cannot be made small compared with this bound
by increasing $g$. Inspecting actual selections gives a density uniform in $g$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 box/.style={align=center,draw=inkblue!76,rounded corners=3pt,inner xsep=4pt,inner ysep=6pt},
 resultbox/.style={box,fill=umberpath!5,text width=2.65cm,minimum height=1.03cm},
 arr/.style={->,draw=inkblue,line width=.6pt,shorten >=1pt,shorten <=1pt}]
\node[box,fill=inkblue!5] (inc) at (-3.5,0) {Pruned incidence graph};
\node[box,fill=inkblue!5] (nib) at (3,0) {Willingness nibble};
\node[box,fill=tealpath!6,text width=12.9cm] (meta) at (0,-1.65)
 {Theorem 1\quad (a) mixed moments and coverage\\
 (b) legality at blank prefixes\qquad (c) safe original lists};
\node[box,text width=8.15cm,minimum height=1.05cm] (erase) at (-2.35,-3.62)
 {Simultaneous cycle and path erasure\\Rooted color pairs $\mathcal P_v$ and mixed squares};
\node[box,text width=2.8cm,minimum height=1.05cm] (pack) at (5.05,-3.62)
 {Conditioning on\\packing density};
\node[resultbox] (l) at (-5.15,-5.55) {Theorem 2\\Edge lists};
\node[resultbox] (c) at (-1.76,-5.55) {Theorem 3\\Total coloring};
\node[resultbox] (b) at (1.63,-5.55) {Theorem 4\\Berge cycles};
\node[resultbox] (d) at (5.05,-5.55) {Theorem 5\\Designs and lists};
\draw[arr] (inc.east)--(nib.west);
\draw[arr] (nib.south)--(nib.south |- meta.north);
\draw[arr] (meta.south -| erase.north)--(erase.north);
\draw[arr] (meta.south -| pack.north)--(pack.north);
\foreach \n in {l,c,b}{\draw[arr] (erase.south -| \n.north)--(\n.north);}
\draw[arr] (pack.south)--node[right,font=\scriptsize,inner sep=1.5pt]{5(a)}(d.north);
\draw[arr] ([xshift=-1pt]erase.south east)--++(0,-.40) -| node[pos=.22,above,font=\scriptsize,inner sep=1pt]{5(b)} ([xshift=-.94cm]d.north);
\end{tikzpicture}
\caption{Conditioning on packing density gives Theorem~\ref{thm:partial}(a).
Erasure gives part~(b) and the partial colorings completed in Theorems~\ref{thm:list}--\ref{thm:berge}}\label{fig:architecture}
\end{figure}

\subsection{The matching law}
All hosts are finite. An assignment is an edge of a hypergraph $\cH$ whose vertices are called
resources. For a matching $\mathcal M$ put $\vac(\mathcal M)=V(\cH)\setminus\bigcup\mathcal M$.
Keep only inclusion-minimal forbidden sets of assignments, and write $\cC_j$ for those of size
$j$. The $b$-pin degree $\Delta_b(\cC_j)$ is the maximum number of members containing a given
set of $b$ distinct assignments. Write $d_v$ for the degree of resource $v$,
$N(x)=\{y:\{x,y\}\in\cC_2\}$ and
$\mathcal L_b(x)=\{P:|P|=b,\ x\notin P,\ P\cup\{x\}\in\cC_{b+1}\}$.

Fix integers $s\ge1$, $\ell\ge2$, constants $C_0,\Gamma\ge1$, $0<\beta\le1$ and
$0\le\delta_0<1$. Assume the following bounds.
\begin{description}
\item[(H1)] Each assignment has size in $[1,s]$ and $D\le Q\le C_0D$. A set $V_0$ of target
resources has degrees in $[(1-\delta_0)Q,Q]$. All other degrees are at most $D$.
\item[(H2)] Distinct resources have codegree at most $D^{1-\beta}$.
\item[(C1)] Every minimal conflict is a matching of size between $2$ and $\ell$.
\item[(C2)] $\Delta_1(\cC_j)\le\Gamma D^{j-1}$.
\item[(C3)] $\Delta_b(\cC_j)\le D^{j-b-\beta}$ for $2\le b<j$.
\item[(C4)] At most $D^{1-\beta}$ members of $N(x)$ contain any given resource.
\item[(C5)] $|N(x)\cap N(y)|\le D^{1-\beta}$ for every $x\ne y$, including intersecting assignments.
\end{description}

\begin{theorem}[Joint estimates and safe original choices]\label{thm:meta}
Fix $0<\xi<1/8$ and $0<\zeta\le\xi/8$. Under {\rm(H1)--(H2)} and {\rm(C1)--(C5)}, there are an
integer $R$ and constants $\theta,\kappa>0$ such that for all sufficiently large $D$ independent
local randomness produces increasing conflict-free matchings
$\varnothing=M_0\subseteq\cdots\subseteq M_R$. Put $\tau=1-\xi$ and $\tau_i=i\tau/R$.

\emph{(a)} Let $F$ be a matching and $H$ a set of resources disjoint from $\bigcup F$, with
$f=|F|$, $h=|H|$ and $f+h\le D^\theta$. There is a preliminary degree event $\mathcal D_H$ of
probability at least $1-\exp(-D^\kappa)$, with $\mathcal D_\varnothing$ the whole space, such
that
\begin{equation}\label{eq:joint}
 \Pr(F\subseteq M_i,\ H\subseteq\vac(M_i),\ \mathcal D_H)
 \le \left(\frac{\tau_i+o(1)}Q\right)^f
 \prod_{v\in H}\min\{1,\,1-\tau_i d_v/Q+\zeta+o(1)\}.
\end{equation}
At $i=R$ this holds unconditionally. For any specified set $U$ of at most $D$ resources and
fixed $\omega_0>0$, except with probability $\exp(-D^{\kappa'})$, simultaneously for all $i$,
\begin{equation}\label{eq:trajectory}
 \left|\,|U\setminus\vac(M_i)|-\tau_i\sum_{v\in U}d_v/Q\,\right|
 \le(\zeta+\omega_0)D .
\end{equation}
The errors are uniform in the prescriptions and the host order. Decisions use bounded incidence
neighborhoods. The local degree and trajectory estimates hold for $\exp(O((\log D)^3))$
specified tests with stretched-exponential failure probability.

\emph{(b)} Suppose each assignment contains exactly one target, called its job. At a specified
job $v$ with $d_v\ge cQ$ for fixed $c>0$, except with probability $\exp(-D^{\kappa''})$, the
same $\sigma_{\rm leg}Q$ or more original choices are individually legal at every prefix at
which $v$ is vacant. Here $\sigma_{\rm leg}>0$ depends on the fixed parameters. A choice is
legal if its addition preserves the matching and avoids all original conflicts.

\emph{(c)} In this one-job setting suppose $Q=\lceil\alpha D\rceil$, $\alpha>1$,
$\cC_2=\varnothing$, and for $\epsilon'=\beta/3$, every $3\le j\le\ell$ satisfies
\[
 |\mathcal L_{j-1}(x)\cap\mathcal L_{j-1}(y)|\le D^{j-1-\epsilon'}\quad(x\ne y),
 \qquad
 \Delta_1(\cC_j;x)\le\Lambda_j QD^{j-2}.
\]
Here $\Delta_1(\cC_j;x)$ counts the rank-$j$ conflicts containing $x$.
Assume $\sum_{j=3}^{\ell}\Lambda_j\alpha^{-(j-2)}\le\Lambda_*$ with $\Lambda_*$ independent of
$\ell$. At a job $v$ let $\Safe(v)$ consist of its original choices individually legal after
removing its own assignment, if present, from $M_R$. Put
\[
 a=1-\alpha^{-1},\qquad h_{\alpha,s,\Lambda_*}=(a/2)^{s-1}\exp(-10\Lambda_*).
\]
For $d_v\ge7Q/8$ and any fixed $0<\sigma\le h_{\alpha,s,\Lambda_*}/64$, for all sufficiently large $D$,
\begin{equation}\label{eq:safe}
             \Pr\bigl(|\Safe(v)|<4\sigma Q\bigr)\le\exp(-D^\kappa).
\end{equation}
The exponent and threshold may depend on the fixed ranks and calendar. The displayed safe
density depends only on $\alpha,s,\Lambda_*$.
\end{theorem}

\subsection{Colorings, packings and correspondence covers}
A proper edge coloring is \emph{acyclic} if every cycle uses at least three colors. Write
$a'(G)$ for the minimum palette size and $\ch'_a(G)$ for the least integer list size which works
for every edge-list assignment. Throughout, $D$ is an integral upper bound on the maximum
degree, $E>0$ denotes a color surplus, and logarithms are natural.

\begin{theorem}[Asymptotic acyclic edge coloring: list and ordinary palettes]\label{thm:list}
For each $E>0$ and all sufficiently large $D$, every finite simple graph $G$ with $\Delta(G)\le D$ satisfies
\[
             a'(G)\le\ch'_a(G)\le\lfloor(1+E)D\rfloor .
\]
The threshold is uniform in $|V(G)|$ and $|\bigcup_{e\in E(G)}L(e)|$. In particular, taking
identical lists of size $\lfloor(1+E)D\rfloor$ yields the asymptotic acyclic edge coloring
conjecture $a'(G)\le\lfloor(1+E)D\rfloor$, and hence $a'(G)=(1+o(1))\Delta(G)$ and
$\ch'_a(G)=(1+o(1))\Delta(G)$ as $\Delta(G)\to\infty$.
\end{theorem}
Properness gives $a'(G)\ge\Delta(G)$. Identical lists on every edge give
$a'(G)\le\ch'_a(G)$.
\begin{corollary}[Cutoffs and girth]\label{cor:cutoff}
The same list size suffices if bichromatic cycles are forbidden only to a fixed length or to
$L=16\lceil(\log D)^2/16\rceil$. For every $E$ there is a constant $g_E$ such that for graphs of
girth at least $g_E$ the full acyclic construction can take its set $J$ of short-cycle ranks to
be empty.
\end{corollary}

A proper total coloring assigns colors to vertices and edges, distinguishing adjacent vertices,
incident edges, and an edge and either endpoint. The acyclic total chromatic number
$\chi''_a(G)$ imposes at least four colors on the vertices and edges of each cycle
together~\cite{sw}.
\begin{theorem}[Acyclic total coloring]\label{thm:total}
For each $E>0$ and all sufficiently large $D$, every finite simple graph with $\Delta(G)\le D$
has a proper total coloring with at most $(1+E)D$ colors in which every cycle uses at least four
colors in total and at least three on its edges. In particular $\chi''_a(G)\le(1+E)D$.
\end{theorem}
At a vertex of maximum degree the vertex and its incident edges have $\Delta(G)+1$ different
colors. Thus $\chi''_a(G)=(1+o(1))\Delta(G)$.

In an $r$-uniform hypergraph, a Berge path of length $j$ consists of distinct edges and distinct
displayed vertices $v_0,e_1,v_1,\ldots,e_j,v_j$, with $\{v_{i-1},v_i\}\subseteq e_i$. A Berge
cycle identifies the two end vertices and allows only this repetition. Extra incidences are
permitted. Proper means that each color class is a matching. Write $a'_B(\cG)$ for the minimum
palette of a proper coloring excluding bichromatic Berge cycles of length at least four. In a
linear hypergraph two edges meet in at most one vertex, so length-two cycles cannot occur.
\begin{theorem}[Berge-acyclic edge coloring]\label{thm:berge}
\emph{(a)} For a nonempty $D$-regular linear $r$-uniform hypergraph, $r\ge2$ and $D\ge2$, every
proper Berge-acyclic edge coloring with $Q$ colors satisfies
\[
                         Q>\tfrac r2(D-1)+1.
\]
For $D=1$ the minimum is one.

\emph{(b)} For fixed $r\ge2$, $m_0\ge1$ and $E>0$, all sufficiently large $D$ satisfy the
following. Every $r$-uniform hypergraph $\cG$ with $\Delta(\cG)\le D$ and pair codegrees at most
$m_0$ has $a'_B(\cG)\le(r-1+E)D$. In particular, when $m_0=1$ all bichromatic Berge cycles are
excluded.
\end{theorem}

\begin{theorem}[Partial designs and partial list colorings]\label{thm:partial}
\emph{(a)} Fix $q>r\ge2$, an integer $g\ge2$ and $\gamma,\eta>0$. Let the resources be the
$r$-sets of $[n]$, or the transversal $r$-sets in $q$ classes of size $n$, and let the blocks be
the $q$-sets, transversal in the second model. Write $N$ for the number of resources, $D$ for
the number of blocks through one resource, and $s=\binom qr$. For all large $n$ there is a law
on packings $\mathcal S$, each containing at least $(1-\gamma)N/s$ blocks and having girth
greater than $g$. Thus no $2\le j\le g$ blocks span at most $j(q-r)+r$ points. For some
$\xi,\theta>0$ and $|F|+|H|\le D^\theta$,
\begin{equation}\label{eq:design}
 \Pr(F\subseteq\mathcal S,\ H\subseteq\vac(\mathcal S))
 \le \bigl[(1-\xi/2)/D\bigr]^{|F|}\eta^{|H|}.
\end{equation}
Here $F$ consists of prescribed blocks and $H$ of prescribed resources.

\emph{(b)} Fix $r\ge2$, $m_0\ge1$ and $\varepsilon>0$. For all sufficiently large $D$, every
$r$-uniform hypergraph of maximum degree at most $D$ and pair codegrees at most $m_0$ admits,
from arbitrary lists of at least $(r-1)D$ colors, a proper partial edge coloring with at most
$\varepsilon D$ blanks at each vertex. It excludes bichromatic Berge cycles of length at
least four, and all bichromatic Berge cycles when the host is linear. In particular, from
lists of $D$ symbols per cell one can fill at least $(1-\varepsilon)D$ cells in every row
and column of a $D$-by-$D$ array, with no repeated symbol in a row or column and no
alternating two-symbol cycle. A common $D$-symbol alphabet gives a partial Latin square.
\end{theorem}

The mixed law in part (a) controls overlapping configurations of logarithmic size under the
explicit extension bound in Corollary~\ref{cor:ext}. The packing host has $Q=D$ and $s=\binom
qr$. For part~(b) trim each list to $Q=(r-1)D$. A hyperedge has $r-1$ possible
exits after an entrance is fixed. At this list size the strict slack in the assignment
probability makes the resulting geometric series converge. This gives a sufficient list
size for partial coloring. The lower bound in Theorem~\ref{thm:berge}(a) concerns complete
colorings of regular linear hosts. In the graph case a $D$-star with identical lists
needs at least $(1-\varepsilon)D$ colors to leave at most $\varepsilon D$ blanks at its
center. For $r\ge3$ the argument gives no corresponding lower bound of $(r-1-o(1))D$
for partial colorings.

A correspondence cover gives each edge a fiber and equips every incident pair with a matching
between its fibers. A proper selection avoids all matched incident pairs. If matchings are
supplied on \emph{all} edge pairs, two interpretations of alternation ask that consecutive
same-parity entries match along a walk, or that all entries of each parity match pairwise. One
can additionally require opposite-parity nonmatches.
\begin{proposition}\label{prop:cover}
Already on $C_4$, incident-pair correspondence data do not determine whether a selection can be
bichromatic in an equality-list representation. In a full permutation cover a connected
component of the cross-fiber matchings can contain an entire fiber.
\end{proposition}
\begin{proposition}\label{prop:star}
Fix $\alpha>1$, $0<\nu<1$ and $T\ge6$. On a $D$-star with identical lists of size
$Q=\lceil\alpha D\rceil$, sample each assignment independently with probability
$\lfloor D^\nu\rfloor/Q$. When each incident same-label pair has its own binary conflict
factor, pruning incidence cycles of length at most $T$ empties a specified spoke with
probability tending to one as $D\to\infty$.
\end{proposition}
\begin{proposition}\label{prop:tree}
For $D\ge3$, $Q\ge D$ and any fixed radius $R\ge2$, there is a tree ball with $Q$ entries
per edge and a proper selection for which every path from the root of length $2\le m<R$
has $D-1$ forward extensions satisfying both all-pairs interpretations. The ball can be
realized in a finite connected $D$-regular Cayley graph of arbitrarily large girth.
\end{proposition}

\subsection{Related work}
Glock, Joos, Kim, K\"uhn and Lichev~\cite{gjkkl} control trackable test functions of
almost-perfect conflict-free matchings. Delcourt and Postle~\cite{dp} obtain perfect or
almost-perfect matchings, including coverage of a distinguished side with degree surplus.
Joos, Mubayi and Smith~\cite{jms} use a second edge family to complete a prescribed cover.
Our erasure argument needs to charge for each prescribed vacancy even after several nearby
assignments have been specified. Section~\ref{sec:erase} uses this factor to count the
possible opposite blank of a square.

For proper list edge coloring the leading coefficient one is due to Kahn~\cite{kahn}.
Alon, McDiarmid and Reed~\cite{amr} proved a linear bound for acyclic edge coloring.
Esperet and Parreau~\cite{ep} obtained $4(\Delta-1)$ for $\Delta\ge2$.
Further probabilistic arguments appear in~\cite{bern,gkpt,flp}. Kirousis, Livieratos and
Singh~\cite{kls} propose $3.142(\Delta-1)+1$. Uyar~\cite{uyar} identifies counterexamples
to particular proof steps in three analyses and gives a codegree-dependent list bound.
For total coloring, Li, Song and Miao~\cite{lsm} give bounds under girth restrictions.

Bohman and Warnke~\cite{bw} and Glock, K\"uhn, Lo and Osthus~\cite{gklo} proved approximate
high-girth existence for Steiner triple systems. Kwan, Sah, Sawhney and Simkin~\cite{ksss}
proved existence of full high-girth triple systems for admissible large orders. For general
approximate and exact design results see~\cite{gjkkl,dp,designexist}. In
Theorem~\ref{thm:partial}(a) the additional conclusion is simultaneous control of specified
blocks and holes in a packing of guaranteed density. Correspondence coloring and its
distinction from list coloring are treated in~\cite{dvorak,bk}. Bonamy, Delcourt, Lang and
Postle~\cite{bonamy} prove local list-size results for proper edge coloring.

\Needspace{12\baselineskip}
\part{Conflict-free matching machinery}
\section{Pruned incidence sampling and witnesses}\label{sec:sample}
A large common link lets one exposed conflict create a second attachment at almost no cost. We
first record such links as pair factors. For virtual inspections a stronger hypothesis rules
them out, so a step with its full complement of free choices adds a tree. The distinction
matters for a circuit that runs through a factor without returning to the tested assignment.

Call $x\ne y$ partners if for some $2\le j<\ell$ their $j$-links intersect in more than
$D^{j-\epsilon'}$ sets, where $\epsilon'=\beta/3$.
Summing common-link sizes over $y\ne x$ first counts at most
$\Gamma D^j$ choices of $P$ and then at most $D^{1-\beta}$ extensions
of each $P$ by (C3). Thus $x$ has at most
$b_*=\ell\Gamma D^{1-2\beta/3}$ partners. Add the pair factors
$\cC_{\rm share}^{(2)}=\{\{x,y\}:x,y\text{ partners}\}$, identifying
duplicates, and denote the augmented family by $\cC'$. Keep every
original factor. A new pair can have intersecting members and can lie
inside an old factor. The single-pin bound holds with
$\Gamma'=\Gamma+1$ for large $D$. Higher-rank codegrees are unchanged.
The bounds in (C4) and (C5) grow by at most $b_*$ and $2b_*$
respectively, so each is at most $D^{1-\beta/2}$ eventually. This
uses (C5) for every distinct pair of endpoints.

First fix the sampling calendar by choosing integers $K,R$ with
\begin{align*}
 c_*&=(\xi/2)^s\exp\left(-16\Gamma'\sum_{j=2}^{\ell}2^{j-1}\right),
 &K&\ge\lceil c_*^{-1}\rceil,\\
 K/R&\le1/4,
 &\frac{(1+\zeta)K+(1+\zeta)^2K^2/2}{R}&\le\xi/4 .
\end{align*}
With this integer $R$ fixed, set
\begin{align*}
 t&=2R+4, & T&=10t+10, & T'&=10t+30,\\
 B&=(\ell+1)(T'+4), & A&=10(\ell+2)(T'+4),\\
 \nu&=\frac{\beta}{24(B+1)},&
 \theta_0&=\min\left\{\frac{\nu}{4},\frac{\beta}{24(A+1)}\right\}.
\end{align*}
In particular $A\theta_0+B\nu<\beta/12$ and $2\theta_0<\nu$. Write
$d=\lfloor D^\nu\rfloor$, $p=d/Q$ and $\mu=K/(Rd)$. Eventually $d>K$.

Sample assignments independently with probability $p$. For any named
set $S$ of assignments let $I(S)$ have their resource incidences and
one node for each augmented factor contained in $S$, adjacent to every
member. Named isolated resources may be included. Simultaneously remove
all sampled assignments lying on simple incidence cycles of length
at most $T$, and rebuild $I$. Next mark every assignment meeting a
resource of degree greater than $(1+\zeta)d$. Also mark an assignment
if it belongs to more than $4\Gamma'd^{j-1}$ surviving rank-$j$
factors for any $j$. Remove all marked assignments and rebuild. On
the resulting host $S_*$ the girth exceeds $T$ and both caps hold.
Write $d_*(v)$ for its degree at $v$.

\begin{lemma}[Witnesses and retained degrees]\label{lem:prune}
Fix a resource $v_0$ and a set $U$ of $m$ named assignments. A witness records a new root
$x_0\ni v_0$, a directed simple incidence circuit, and every member of each traversed conflict.
Denote its assignment set by $A(W)$.
\begin{enumerate}
\item In the augmented host take circuits through $x_0$ of length at most $T$ and put $\pi=p$.
\item If $\cC_2=\varnothing$ and there are no partners, take circuits of length at most $T'$
either through $x_0$ or through a conflict $h\ni x_0$. In the latter case prefix the traversal
by $x_0h$ and record every member of $h$. Put $\pi=2p$.
\end{enumerate}
In both cases, for a constant $C$ independent of $U,v_0,D$,
\begin{equation}\label{eq:witness}
       \sum_{W:\,x_0\notin U}\pi^{|A(W)\setminus U|}
       \le C(m+B+3)^A (Q\pi)^B D^{-\epsilon'} .
\end{equation}
Thus in the second case the weights dominate any independent union sample with inclusion
probabilities at most $2p$. If in this case resource codegrees are $O(1)$, the multiple-pin
counts are $O(D^{j-b-1})$, and distinct links of the same rank are disjoint, the saving
in~\eqref{eq:witness} improves to $D^{-1}$. In the real sample, at any specified resource $v$,
except with probability $\exp(-D^{\kappa_1})$,
\begin{equation}\label{eq:list} |d_*(v)-dd_v/Q|\le\zeta d .\end{equation}
\end{lemma}
\begin{proof}
Start with the induced graph on all of $U$ and the isolated name $v_0$
if necessary. Add the root at $v_0$ and traverse the cycle. A resource
step names its exit assignment. A conflict step names the entire
traversed factor and designates its exit. For a circuit through $h$, first expose all of $h$ and
choose its first circuit member. Traverse the circuit back to $h$ even if it misses $x_0$. After
each step include
\emph{all} incidences on the enlarged set of names. There are at most
$B$ new assignments. At a step adding $n\ge1$ assignments, the
unrestricted number of choices after naming old pins is $O(D^n)$ by
(H1), (C2) and (C3). We identify steps costing only
$O(D^{n-\epsilon'})$, apart from a polynomial number of ways to name
old incidences. Call these steps counted with a saving.

At the root or a resource step, a new assignment at a specified
resource hits a second old resource in at most $D^{1-\beta}$ ways by
(H2). A new pair with an old assignment costs at most
$D^{1-\beta/2}$ by augmented (C4). Completion of a larger conflict
with old pins costs at most $D^{1-\beta}$ by (C3) on all its other
members. A partnership with any old assignment costs at most $b_*$
choices. Otherwise the new assignment and its resources attach at
the single old resource.

At a conflict step with positive growth, two or more old pins in the
traversed factor already give the saving by (C3). A new partner reached
via a pair costs at most $b_*$. The remaining case is an original
conflict $\{x\}\cup Z$, with sole old anchor $x$ and $|Z|=n$.
If a member of $Z$ hits an old resource, use (C4) for $n=1$.
For $n>1$ choose that member in at most $Q$ ways and apply (C3)
with two pins in the traversed factor. A new member partnered to an
old assignment has at most $b_*$ choices, with the same two-pin bound
when $n>1$. The members of $Z$ are disjoint at resources by (C1).

Consider another completed factor $P\cup Z'$ crossing from old names
$P\ne\varnothing$ to $\varnothing\ne Z'\subseteq Z$. If
$a=|Z'|<n$, first choose $Z'$ at cost $O(D^a)$ using that factor,
then complete the traversed factor from the $a+1$ pins $Z'\cup\{x\}$.
This saves $D^\beta$. For $a=n$ and $|P|\ge2$, (C3) on $P$ gives
the saving directly. For $a=n$ and $P=\{w\}$ we have $w\ne x$ by
deduplication. For $n=1$ use augmented (C5) at $x,w$. For $n\ge2$
the two original links have at most $D^{n-\epsilon'}$ common members
unless $w$ and $x$ are partners. In the exceptional case their pair
factor is already present. For circuits through the root in the augmented host, factors wholly
inside $Z$ do not enter the following separation argument.

To see that some saving must occur, delete $x_0$ from each successive
induced graph, leaving its incident factor nodes. As long as no step
has a saving, $x_0$ has no named partner, and its neighbors lie in
distinct components of this deletion graph. At the root only $v_0$
was old. A new resource step attaches at one old resource. At a
conflict step with anchor $x\ne x_0$, every further old attachment is
at a partner of $x$, in its component via their old pair factor.
None can be $x_0$. For $x=x_0$ there is no such partner, and there is
exactly one new incidence at $x_0$, the traversed factor. The
entire addition lies beyond that incidence after deletion of $x_0$.
No unpaid step creates an old--new partnership, and a step with zero
growth changes no induced incidences. This proves the invariant,
including when $I(U)$ has cycles of its own. A simple cycle through
$x_0$ would join two of its neighbors after deletion.

In the second case we have a stronger invariant. Every positive step without a saving attaches a
tree at one old node. For a resource step this was just proved. At a conflict step $h=\{x\}\cup
Z$, the members of $Z$ are mutually disjoint, and no additional conflict can lie inside $Z$,
since it would be a proper subset of the inclusion-minimal conflict $h$. There are no auxiliary
pairs. Any other completed factor crossing to old names costs the saving above, including the
last single-anchor case since there are no partners. The new resource and conflict incidences
therefore form the star of $h$ with pendant resource stars. A previously exposed $h$ can be
revisited with zero growth. If no step saves, every circuit lies entirely in the initial induced
graph. Both $x_0$ and any $h$ incident with it are absent there, proving the saving for
\emph{both} kinds of inspection circuit.

Each of at most $T'+4$ steps needs at most $2\ell+4$ old indices to
specify the traversed pins, one exceptional factor, a resource and an
exit. Ranks, orientations and positions inside assignments or factors
cost a constant. A step without growth can name the entire factor from
old indices. Thus $(m+B+3)^A$ covers all indices, including the step
where the saving is taken. Multiplying by $\pi^n$ per step and using $D\pi\le Q\pi$
proves~\eqref{eq:witness}. Under the sharper bounds in the statement, a second old resource
costs $O(1)$ choices, every use of a multiple-pin bound saves a full factor $D$, and the
exceptional common-link case is empty. These exhaust the saving steps in the second case.

For $b=\lfloor D^{\theta_0}\rfloor$ and $m\le Bb$ the right side
of~\eqref{eq:witness} is at most $D^{-\beta/5}$ eventually. If short
cycles remove at least $\zeta d/2$ assignments at $v$, choose $b$
successive witnesses, each rooted outside the preceding union, since
$Bb=o(d)$. The expected number of these lists is at most
$D^{-\beta b/5}$ because the product of the successive weights is exactly
the probability of sampling their union. The same ordered-witness argument applies to the union
sample at $2p$, since $2^B$ is fixed. In either version any fixed positive fraction of $d$
distinct defective roots gives this bound. For the real experiment the initial degree at $v$ is
binomial with mean $dd_v/Q\le d$ and deviates by $\zeta d/2$ with
probability $\exp(-\Omega(d))$. A union bound gives the same type
of tail for excess over $(1+\zeta)d$ at any of the $O(sQ+1)$ resources
on candidate assignments at $v$.

After pruning, petals at one assignment are disjoint by the four-cycle test.
Condition on sampling that assignment and put $b_j=\lfloor4\Gamma'd^{j-1}\rfloor+1$.
\[
 \Pr(\text{$b_j$ disjoint rank-$j$ petals are sampled})\le
 \frac{(\Gamma'D^{j-1}p^{j-1})^{b_j}}{b_j!}
       \le (\mathrm e/4)^{b_j}.
\]
This union bound dominates rejection at the factor cap without conditioning
on pruning. Summing over ranks and the at most $Q$ candidates completes
the degree estimate.
\end{proof}

For the binomial estimates used here and below, independence gives
$\EE\exp(zX)\le\exp((e^z-1)\EE X)$ for every real $z$ and any sum $X$ of independent indicators.
Exponential Markov bounds at a fixed relative deviation follow by taking $z$ of the
corresponding sign.

\section{Willingness, branch relaxation and joint estimates}\label{sec:nibble}
\subsection{Equal marginals on the pruned host}
Fix $S_*$. Give every assignment $x$ an independent time $T_x$ with
mass $\mu$ at each $i=1,\ldots,R$, remaining mass at $\infty$, and an
independent uniform coin $U_x$. Use the same independent variables
also on assignments discarded in pruning, for the certificate in
Theorem~\ref{thm:meta}(b). Only retained assignments act.

When $T_x=i$, test its coin against a deterministic threshold $a_i(x)$
and test each incident factor, including resources. In a test at
factor $h$, another member $y$ signals if $T_y=i$ or if it was
\emph{willing toward $h$} in an earlier round. A resource passes
when it receives no such signal. A conflict passes unless all other
members signal. An acting assignment is willing toward $h$ if it
passes its coin and every test apart from the one at $h$. It is
selected into $M_i$ if it passes all tests. Raw signals in the same
round are simultaneous. Two assignments selected at one resource
would violate the later test there. Likewise a latest selected member
of a fully selected conflict would see all others signal, including
at ties. Thus the resulting increasing matchings avoid $\cC'$.

\begin{lemma}[Equal marginals]\label{lem:law}
Thresholds can be chosen locally on the fixed host so that every
retained assignment has selection probability $\tau/(Rd)$ at each
round and $\tau_i/d$ by round $i$.
\end{lemma}
\begin{proof}
Let $w_{yh}(i')$ be the probability of willingness from $y$ toward $h$
at time $i'$. Define the coefficients in increasing order of time by
\begin{align*}
 z_{yh}&=\mu+\sum_{i'<i}w_{yh}(i'),&
 P_{hx}&=
 \begin{cases}
 \displaystyle\prod_{y\in h\setminus\{x\}}(1-z_{yh}),&h\text{ a resource},\\
 \displaystyle 1-\prod_{y\in h\setminus\{x\}}z_{yh},&h\text{ a conflict},
 \end{cases}\\
 b_i(x)&=\prod_{h\ni x}P_{hx},&
 a_i(x)&=\min\{1,\tau/(Kb_i(x))\},
\end{align*}
taking $a_i(x)=1$ for $b_i(x)=0$. In these products $h$ denotes its
incident assignments. A message computed with its parent factor
omitted uses only child branches. Each time decrement adds at most
two incidence edges to the support and a same-round signal reads only
a time. Radius $t$ therefore suffices, also for testing vacancy at a
resource. These balls are trees since $2t+1<T$. Distinct child branches
have independent time and coin coordinates and cannot read the acting
assignment's coordinates. A single time cannot signal both as a
current proposal and an earlier willingness. Induction thus gives
\[
 w_{xh}(i)=\mu a_i(x)\prod_{h'\ni x,\,h'\ne h}P_{h'x},
 \qquad \Pr(x\text{ selected at }i)=\mu a_i(x)b_i(x)\le\tau/(Rd).
\]

Consider failure at a resource in the unconditional law on this host.
If there is an earlier willingness, take its earliest round among
\emph{all} members, including the test assignment. Its sender was
selected unless two raw times at the resource tied in that round.
Current proposals, earlier ties and earlier selections therefore bound
the failure probability by
\[
 |h|\mu+R\bin{|h|}2\mu^2+|h|\tau/d
 \le \xi/4+(1+\zeta)\tau\le1-\xi/2.
\]
The hypothetical branch test reads none of the acting assignment's coordinates, so the same
upper bound on failure holds conditional on its time being $i$. Prior willingness of $y$ toward
a conflict of size $j$ either selected $y$ or failed at that conflict.
Failure needs all $j$ raw times finite. Consequently
\[
 z_{yh}\le \tau/d+(K/d)^j+\mu\le 2/d
\]
for large $d$, since $K/d<1$ and the largest correction occurs at
$j=2$. Independence of the
other members bounds the conflict failure by $(2/d)^{j-1}$. In
particular the rank-two contribution, at the largest allowed
multiplicity, is at least $(1-2/d)^{4\Gamma'd}\ge e^{-16\Gamma'}$.
Using $\log(1-u)\ge-2u$ for $u\le1/2$ in each rank gives
\[
 b_i(x)\ge(\xi/2)^s\prod_{j=2}^{\ell}
   (1-(2/d)^{j-1})^{4\Gamma'd^{j-1}}\ge c_*.
\]
Since $Kc_*\ge1$, the selection bound is attained. The possible
selection rounds are disjoint. Coefficients depend only on the
pruned graph within bounded distance by their forward recursion.
\end{proof}

\subsection{Cutting paths between prescribed centers}\label{sec:moments}
When vacancies are prescribed only at jobs and each assignment
contains exactly one job, two blank centers cannot be at distance two. For vacancies at general resources, a single assignment of size two can cover both centers. Figure~\ref{fig:tree} shows the shared assignment $y$
with one further incidence. Allowing the raw time
of $y$ in both vacancy tests leaves them dependent, even when their
incidence neighborhood is a tree. We partition according to the
finite times of all such shared assignments. When the time is finite
we pay for it and drop the affected vacancy tests. On the other
branches the time can be fixed to infinity in both tests.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,
 res/.style={rectangle,draw=inkblue,fill=white,minimum size=6pt,inner sep=0pt},
 asn/.style={circle,fill=inkblue,inner sep=2pt},
 split/.style={draw=umberpath,thick,densely dashed}]
\draw[tealpath,thick] (-2.6,.65)--(-1.65,0)--(-2.6,-.65);
\draw[umberpath,thick] (2.6,.65)--(1.65,0)--(2.6,-.65);
\draw[inkblue,thick] (-1.65,0)--(0,0)--(1.65,0);
\draw[inkblue] (0,0)--(0,.72);
\node[res] at (0,.72) {};
\foreach \x in {-2.6,2.6}{\foreach \y in {-.65,.65}{\node[asn] at (\x,\y) {};}}
\node[res,label=below:$u$] at (-1.65,0) {};
\node[res,label=below:$v$] at (1.65,0) {};
\node[asn,label=below:$y$] at (0,0) {};
\draw[split] (-.87,-.20)--(-.69,.20) (.69,-.20)--(.87,.20);
\node[anchor=west] at (3.15,.36) {$T_y=\infty$ \quad test $u$ and $v$};
\node[anchor=west] at (3.15,-.36) {$T_y<\infty$ \quad omit $u$ and $v$};
\end{tikzpicture}
\caption{Squares are resources and dots are assignments. On the part $\mathcal E_A$
of the partition the cuts remove the coordinate of $y$ from both tests.
For $y\in A$ a single finite time pays for the two omitted resources. The third resource above
$y$ illustrates a rank-three
host.}\label{fig:tree}
\end{figure}

\begin{lemma}[Joint prescriptions on a fixed host]\label{lem:joint}
Suppose $F\subseteq S_*$ is a matching, $H$ misses $\bigcup F$, and
$m=|F|+|H|\le D^{\theta_0}$. Put $h=|H|$, $f=|F|$ and
\[
 Y_H=\{y\in S_*:|y\cap H|\ge2\},\quad N_Y=|Y_H|,\quad
 b_{\min}=1-(1+\zeta)\tau>0 .
\]
Write $p_F=\tau_i/d+(m+N_Y)K^2/d^2$ and
$b_v=\min\{1,1-d_*(v)\tau_i/d+(m+N_Y)K/d\}$. Then
\begin{equation}\label{eq:tree}
 \Pr(F\subseteq M_i,\ H\subseteq\vac(M_i)\mid S_*)
 \le p_F^f\prod_{v\in H}b_v\left(1+\frac{K}{d b_{\min}^s}\right)^{N_Y}.
\end{equation}
\end{lemma}
\begin{proof}
Two resources have at most one common retained assignment, by the
girth bound. Hence $N_Y\le\bin h2$. Let $\mathcal E_A$, for
$A\subseteq Y_H$, specify that exactly $A$ has finite time in $Y_H$.
Put $H_A=H\setminus\bigcup A$. Retain all $f$ assignment centers,
including those close to $A$, and the resource centers in $H_A$.
No pin is in $Y_H$. At each retained center mark its paths to every
other retained center and every member of $Y_H$ within distance $2t$.
There are at most $m+N_Y$ paths. All keep thresholds below are the
original fixed-host values.

At an assignment center omit any conflict test which is first on a
marked path. If that path starts through a resource, ignore the
signal from the particular next child there. The path cannot end at
the first resource because the pins miss $H$. Passing the original
tests implies passing these relaxed tests. A difference needs finite
times both at the pin and at an ignored child. Failure of an omitted
conflict needs finite times at all its other members, so one fixed
member suffices for this bound. The increase is at most
$(m+N_Y)(K/d)^2$. Lemma~\ref{lem:law} gives the marginal bound $p_F$.

At a retained vacancy $v$ designate the first child on each marked
path. Force those children to have time $\infty$ and calculate the
vacancy with their branches removed. As an additional way to pass,
allow a finite raw time at any designated child \emph{outside} $Y_H$,
reading just that time. Designated children in $Y_H$ incident with
$v$ lie in $Y_H\setminus A$ and are already infinite on $\mathcal E_A$.
If a real vacancy occurs on $\mathcal E_A$, then either the additional
test passes or all designated times are infinite. In the latter case
the forced computation agrees with the original, since an infinite
child sends no willingness and no signal. To bound the marginal on
the unconditioned host tapes, couple the forced computation to the
original by using the same remaining tapes. They and the additional
test can change the vacancy indicator only when some designated
child has finite time. Selections at $v$ are disjoint, so its actual
vacancy probability is $1-d_*(v)\tau_i/d$. This proves the bound $b_v$,
including when $v$ is close to members of $A$ disjoint from $v$.

We check the supports of these upper events. Centers farther than
$2t$ have disjoint balls. For closer centers the two balls and their
path lie in one radius-$(3t+1)$ tree since $2(3t+1)+1<T$. Two pins
at distance two share a conflict and both omit it. At distance at
least four their first factors are distinct and neither reads the
next path assignment. A pin and a blank are at odd distance at least
three. On a path $x,h,y,v$ the pin discards $y$ or $h$, and the blank
reads at most $T_y$. Longer such paths separate them at least as
far. For blanks at distance at least four the two first children
are distinct and each is a leaf of its own support. At distance two
the common child is in $Y_H$, and neither uses its tape. Off-path
branches of this tree have a unique attachment. Finally a path to
any $y\in Y_H$ inside a support ball is itself marked. The pin cuts
before $y$, the incident blank discards it, and a nonincident blank
stops at its first child. The upper events are therefore mutually
independent and independent of $\mathcal E_A$.

On a given part of the partition we have paid $p_F^f$ and all
$b_v$ for $v\in H_A$. The omitted resources number at most
$\min(h,s|A|)$ and $b_v\ge b_{\min}$. Since the part has probability
$(K/d)^{|A|}(1-K/d)^{N_Y-|A|}$, the extra factor upon summation
is at most
\[
 \sum_{j=0}^{N_Y}\bin{N_Y}j(K/d)^j b_{\min}^{-\min(h,sj)}
       \le (1+K/(d b_{\min}^s))^{N_Y}.
\]
This proves~\eqref{eq:tree} also for $h=0,1$, when $Y_H$ is empty.
\end{proof}

\paragraph{Returning to the sampled host.}
The extra factor in~\eqref{eq:tree} costs $1+O(h/d)$ per vacancy
when $h>0$. The additive error in the pin numerator is
$O((m+h^2)/d)=o(1)$ and the error inside each vacancy base is
$o(1)$, since $2\theta_0<\nu$. Let $\mathcal D_H$ be the event that \eqref{eq:list} holds at all
$v\in H$, and restrict first to its hosts. A missing member of $F$ contributes
zero, and initial survival of all members has probability at most
$p^f$. Integrating the fixed-host bound thus changes the pin
denominator from $d$ to $Q$. It changes $d_*(v)\tau_i/d$ to
$\tau_i d_v/Q$ with error at most $\zeta$. To cap vacancy bases at
one, drop the prescriptions whose resulting deterministic bases exceed
one and apply the estimate to the rest, using the original $m$ to
bound every error. This gives~\eqref{eq:joint}. Intersecting
$\mathcal D_H$ with further tests only decreases the joint probability.

A union bound makes the exceptional host probability at most
$h\exp(-D^{\kappa_1})$. At final time every nonempty comparison
product is at least $\exp(-O(D^\theta\log D))$, since the pin
numerator tends to $\tau>0$ and the vacancy bases are bounded away
from zero. Taking $\theta<\min(\theta_0,\kappa_1/2)$ absorbs the
exception into an $o(1)$ enlargement of the bases. Equivalently, first
drop any deterministic vacancy factors that would require capping
after this enlargement. If no constraints remain, the bound is one.

\paragraph{Coverage of several resources by one assignment.}
Fix the host and $l\le D^{\theta_0}$ distinct resources $U_l$. Write
$\pi_v=d_*(v)\tau_i/d$. Joint vacancy has bases $1-\pi_v+o(1)$ by
Lemma~\ref{lem:joint}. For joint coverage, first specify the matching
$A$ of selected assignments that contain at least two members of
$U_l$. Choose a separate incident assignment for each resource still
to be covered, requiring all these choices to be distinct and outside
$A$. Dropping incompatible choices, the pin-only estimate bounds a
term by $[(\tau_i+o(1))/d]^{|A|+|U_l\setminus\bigcup A|}$.
The remaining resources have at most $d_*(v)$ choices each. For fixed
$0<b<1$ use enlarged coverage bases $\pi_v+b$, eventually absorbing
the uniform error. Charging the dropped bases costs at most $b^{-s|A|}$.
There are at most $\bin l2$ candidate shared assignments. Summing
over $A$ costs at most $(1+C_b/d)^{\bin l2}$, or $1+o(1)$ per
resource. Hence $\pi_v+2b$ is a valid base for large $D$, also at
small or zero degrees.

For a count $X$ on $U$ with upper joint bases $b_v$,
$\EE(X)_l\le(\sum_{v\in U}b_v)^l$ on the fixed host, by counting
ordered distinct tuples. Here $(X)_l=X(X-1)\cdots(X-l+1)$. Take
$l=\lfloor D^{\theta_0}/3\rfloor$. Above $\sum b_v+\omega_0 D/3$ the
falling factorial is at least $(\sum b_v+\omega_0 D/3-l)^l$.
Since $\sum b_v\le2D$ and $l=o(D)$, Markov's inequality gives a
tail $\exp(-\Omega_{\omega_0}(l))$ for large $D$. If $|U|<l$ such an excess
is impossible. Apply this once to coverage and once to vacancies
with $2b<\omega_0/4$, then use~\eqref{eq:list} on $U$. This
proves~\eqref{eq:trajectory} after a union over the fixed number of
rounds. Every preliminary and selection test uses bounded incidence
radius, and partners have a common link visible within bounded
distance in the original incidence graph. Its degrees are polynomial
in $D$. The asserted unions over local tests, in particular in balls
of radius $O((\log D)^2)$, preserve a stretched-exponential tail.
This finishes Theorem~\ref{thm:meta}(a).

\section{Legality in the original lists and virtual inspection}\label{sec:virtual}
\subsection{A certificate valid at every blank prefix}
\paragraph{The product-space inequality.}
We include the binary case of Talagrand's convex-distance inequality~\cite[Theorem~4.1.1]{tal}.
For an event $A$ of positive probability in a finite product of bits, let $d_A(x)$ be the
minimum Euclidean norm in the convex hull of the mismatch vectors $(\mathbf1_{x_j\ne y_j})_j$
for $y\in A$. Then
\begin{equation}\label{eq:tal} \EE \exp(d_A^2/4)\le1/\Pr(A).\end{equation}
Induct on the number of bits, the empty product being immediate. Order the two sections so that
their masses are $u\ge v$ and put $p_0=v/u$. Over the larger section the exponential moment is
at most $1/u$. Over the other section, mix closest convex combinations from that section and
from the larger one with weights $\lambda,1-\lambda$. Convexity of the squared norm in the old
coordinates, the contribution $(1-\lambda)^2$ of the last coordinate, H\"older's inequality and
induction bound the conditional moment by
$u^{-1}p_0^{-\lambda}\exp((1-\lambda)^2/4)$.
For $p_0=0$ use $\lambda=0$. For $0<p_0\le1$ put $l_0=-\log p_0$ and choose
$\lambda=\max(0,1-2l_0)$. To bound the factor after $u^{-1}$ by $2-p_0$ for $0\le l_0\le1/2$, it
suffices to check $e^{l_0-l_0^2}\le2-e^{-l_0}$, since the derivative of
$\log(2-e^{-l_0})-l_0+l_0^2$ is $2[l_0-(1-e^{-l_0})/(2-e^{-l_0})]\ge0$. For $l_0\ge1/2$ the
factor stays $e^{1/4}$. If $\pi$ is the mass of the last-bit value for the smaller section,
averaging gives
$[1+\pi(1-p_0)]/u\le1/[u(1-\pi(1-p_0))]=1/\Pr(A)$.
This proves~\eqref{eq:tal}. If every mismatch vector has scalar product at least $b$ with one
nonnegative unit vector, the same holds for its convex hull, hence $d_A\ge b$.

\begin{proof}[Proof of Theorem~\ref{thm:meta}(b)]
Mark each assignment that was sampled and has a finite raw time,
before any pruning. These bits are independent with density
$q_0=pR\mu=K/Q$, and every selection is marked. At a fixed job $v$
consider a candidate $x\ni v$. A singleton outside the job meeting
another resource of $x$, or a petal $C\setminus\{x\}$ of an original
conflict through $x$, is a possible obstruction. Discard obstructions
that include another assignment at $v$. At a blank prefix none of
those assignments has been selected. If no remaining obstruction is
fully marked, $x$ is legal at all such prefixes.

The probability of this sufficient event is at least
\[
 \pi_{\rm leg}=\exp\left(-2\left[sK+\Gamma\sum_{j=2}^{\ell}K^{j-1}\right]\right).
\]
Indeed, the avoidance events are decreasing in the independent marks
and hence positively associated. This follows by induction on the
number of bits, since conditional expectations of decreasing functions
are ordered in the same direction on the last bit. The sum of the
individual obstruction probabilities is at most the bracketed
quantity by (C2) and $D/Q\le1$. Each individual probability is
eventually at most $1/2$, so the product lower bound follows.

For an outside bit $y$, define its load as the number of candidates
at $v$ having an obstruction through $y$ whose other bits are marked.
This ignores the value of $y$. We bound all loads by
$B_1=\lceil D^{1-\beta/2}\rceil$. Expose lists of distinct candidates
with such witnesses, weighting just the additional required marks.
If at most $m$ bits have been named, including $y$, the weight of
one extension is at most
\begin{equation}\label{eq:load}
                   C(m+1)^\ell D^{1-\beta}.
\end{equation}
For a resource singleton, the job and one of the at most $s$ resources
of $y$ are distinct and (H2) applies. A rank-two conflict uses (C4)
at $y,v$. For a larger conflict of rank $j$, name its $b\ge1$
already known petal members, including $y$. If $b<j-1$, choose $x$
in at most $Q$ ways, use (C3) at the $1+b$ pins, and pay
$q_0^{j-1-b}$. The cost per set of named pins is $O(D^{1-\beta})$.
If $b=j-1$, (C3) on the entire petal counts the possible $x$.
This proves~\eqref{eq:load}.

For $l_1=\lfloor D^{\beta/(10\ell+10)}\rfloor$ the extension bound
at $m\le1+\ell l_1$ is $o(B_1)$. A load exceeding $B_1$ gives at
least $(B_1/2)^{l_1}$ ordered lists. As in~\eqref{eq:witness}, each
union of necessary bits pays its product weight exactly once.
The failure probability is $\exp(-\Omega(l_1))$, even after a union
over the $D^{O(\ell)}$ bits visible at this job.

Set $n=d_v$. Let $X$ be the maximum number of distinct candidates
certified blocked by one fully marked obstruction each, using each
bit at most $B_1$ times. Then $\EE X\le(1-\pi_{\rm leg})n$, and on the load
event this is the number blocked by the raw-mark certificate. Markov's inequality gives
$\Pr(A_0)\ge \pi_{\rm leg}/(2-\pi_{\rm leg})$ for $A_0=\{X\le(1-\pi_{\rm leg}/2)n\}$. At an
outcome with $X>(1-\pi_{\rm leg}/4)n$, let $a_y$ be the multiplicities in an
optimal certificate. They satisfy $\sum a_y^2\le B_1\ell n$.
Any move to $A_0$ destroys at least $\pi_{\rm leg}n/4$ certified candidates,
because the undestroyed certificates still obey the original cap.
The weighted Hamming distance, with weights
$a_y/\sqrt{B_1\ell n}$, is therefore at least $\pi_{\rm leg}n/(4\sqrt{B_1\ell n})$
to every point of $A_0$. These nonnegative weights have Euclidean
norm at most one. Thus \eqref{eq:tal} with exponential Markov gives
\[
 \Pr\bigl(X>(1-\pi_{\rm leg}/4)n\bigr)
 \le \frac{2-\pi_{\rm leg}}{\pi_{\rm leg}}\exp\left(-\frac{\pi_{\rm leg}^2 n}{64 B_1\ell}\right).
\]
Indeed that inequality bounds $\Pr(A_0)\Pr(d_{A_0}\ge u)$ by
$e^{-u^2/4}$. Since $n\ge cQ$, the exponent has order at least
$D^{\beta/2}$. On the intersection of the two good events the same
$\sigma_{\rm leg}Q$ choices, with $\sigma_{\rm leg}=c\pi_{\rm leg}/4$, work at every blank round.
\end{proof}

\subsection{Inspecting choices against actual selections}
\begin{proof}[Proof of Theorem~\ref{thm:meta}(c)]
The calendar in part (b) pays for raw marks even at assignments that never pass their tests. We
use the real selection probability $\tau/d$ on a fixed host, without exposing information about
the selection when constructing the tests.

\emph{Independent roots.} At the tested job $v$, inspect each original assignment independently
with probability $p$, independently of all real tapes. Form an auxiliary incidence graph from
these choices and the real sample \emph{before} pruning. Union coordinates are independent and
their probabilities are at most $2p$. The number inspected has mean at least $7d/8$ and the
coincidences with the real sample have mean at most $d^2/Q=o(d)$. Except with probability
$\exp(-\Omega(d))$, at least $13d/16$ assignments were inspected and at most $d/32$ coincide.
Discard coincidences. Discard also any root on a circuit of length at most $T'$, or incident
with a conflict factor on such a circuit. Lemma~\ref{lem:prune}, with the entire prefixed factor
included in its witness, bounds this last loss by $d/32$ except with stretched-exponential
probability. At least $3d/4$ virtual roots remain. For the virtual root $(uv,c)$, take real
assignments $(ux',b),(x'y,c),(yv,b),(x'z,b),(zy,b)$. In Figure~\ref{fig:inspection} the square
factor and the real $b$-resource chain through $x',z,y$ make a length-eight circuit through that
factor, while the root lies on none.

\emph{Branch sizes.} A real sampled non-job resource of a candidate has mean degree at most
$Dp\le(1-a)d$. Except with probability $\exp(-\Omega_a(d))$, all at most $(s-1)Q$ of these
resources have at most $(1-3a/4)d$ members. Count at a surviving root $x$ only conflicts whose
other members all belong to the real pruned host. Two distinct such factors have disjoint
petals, since a shared child closes a four-cycle through $x$. For rank $j$ the sum of the
pre-pruning petal weights at a named root is at most
\[
        m_j=\Lambda_j\alpha^{-(j-2)}d^{j-1}.
\]
For fixed $\Lambda_j>0$, the existence of $\lfloor4m_j\rfloor+1$ disjoint sampled petals has
probability at most $(\mathrm e/4)^{\lfloor4m_j\rfloor+1}$, by the unordered-family bound. Ranks
with $\Lambda_j=0$ supply no factors. Union over at most $Q\ell$ tests gives the claimed
stretched-exponential error. Equivalently, if upper bounds are allowed to vary with $D$, replace
$m_j$ in the cap by $m_j+\sqrt d$. This replacement works because the additional contribution to
the logarithm of the success probability is $o(1)$ for fixed $\ell$.

\emph{Disjoint tapes.} Condition on both samples, including all pruning decisions. A root
requires each of its non-job resources to be free of real selections and at least one child of
each counted conflict to be unselected. Selection coefficients are those of the real host. Each
resource group reads assignment tapes at distance at most $t+1$ from that resource, and each
conflict child reads to distance $t$ from itself. The root and its virtual factors are absent
from the real host. There are five possible intersections.
\begin{enumerate}
\item Two distinct resource groups of one root would give a real path of length at most $2t+2$
between the resources. Closing at the virtual root gives a forbidden circuit.
\item A resource and a child of a virtual conflict $h$ give a real path from that resource to
the child. Adjoining $h$ and the root closes a circuit of length at most $2t+4$.
\item Two different children of $h$ give a real path of length at most $2t$ between them.
Closing at $h$ gives a circuit through $h$ whether or not it visits the root.
\item Children of distinct virtual factors at the same root give a path between the factors
avoiding the root, also if the children coincide. Closing at the root costs at most $2t+4$.
\item From distinct roots at the same job a shared tape gives two paths beginning through
non-job incidences. A path returning to the job is truncated at its first visit and closed by
its own root--job edge. Otherwise join the roots by a simple subpath of the union and close
through the common job. Its interior misses both virtual roots. The length is at most $2t+8\le
T'$.
\end{enumerate}
All five possibilities contradict survival. In particular the groups are independent both within
and across roots, with the original real coefficients held fixed.
A resource succeeds with probability at least $1-(1-3a/4)\tau\ge3a/4$, by Lemma~\ref{lem:law}
and a union bound over its members. A rank-$j$ factor fails with probability $(\tau/d)^{j-1}$
because its children are independent. Thus the success probability at each surviving root is at
least
\[
 (3a/4)^{s-1}\prod_{j=3}^{\ell}
       (1-(\tau/d)^{j-1})^{4m_j}
 \ \ge\ (a/2)^{s-1}e^{-10\Lambda_*}=h_{\alpha,s,\Lambda_*},
\]
using $\log(1-u)\ge-2u$ for $u\le1/2$. With varying caps the exponent before the relaxation is
$-8\Lambda_*-o(1)$, which suffices when $\Lambda_*>0$. A zero value of $\Lambda_*$ makes the
product empty. If $s=1$ the resource product is empty. A successful root is individually safe
because any blocking conflict after removing the job's own assignment would have all its other
members selected in the real pruned host.

\emph{Returning to the original list.} Write $h_*=h_{\alpha,s,\Lambda_*}$. Conditional
independence gives at least $h_*d/3$ successful tests except with probability
$\exp(-\Omega(h_*d))$ on the sampling bounds. Given the real experiment \emph{alone}, the number
of inspected safe choices is binomial with mean $p|\Safe(v)|$. If $|\Safe(v)|<h_*Q/8$, Markov's
inequality gives probability at least $5/8$ of seeing fewer than $h_*d/3$ inspected safe
choices. Every successful test is counted among those choices. Integrating both estimates
proves~\eqref{eq:safe}, since $4\sigma\le h_*/16$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.94cm,y=.94cm,font=\footnotesize,
 vertex/.style={circle,inner sep=1.6pt,fill=inkblue},
 barm/.style={draw=tealpath,line width=1.3pt},
 othercolor/.style={draw=inkblue,line width=1.1pt},
 blank/.style={draw=inkblue,dash pattern=on 4pt off 2pt,line width=1pt},
 erased/.style={draw=umberpath,line width=1.2pt}]
\node[anchor=west,text=inkblue,font=\small\bfseries] at (0,2.50) {A defect at a virtual factor};
\node[anchor=west,text=inkblue,font=\small\bfseries] at (7,2.50) {Tracing between two blanks};
\draw[gray!50] (6.55,-1.43)--(6.55,2.73);
\coordinate (u) at (.65,1.75);\coordinate (v) at (5.68,1.75);
\coordinate (x) at (1.32,.27);\coordinate (y) at (5.01,.27);
\coordinate (z) at (3.17,-.95);
\draw[blank] (u)--node[above] {$c$} (v);
\draw[barm] (u)--node[left] {$b$} (x) (y)--node[right] {$b$} (v);
\draw[othercolor] (x)--node[above] {$c$} (y);
\draw[barm] (x)--node[below left] {$b$} (z)--node[below right] {$b$} (y);
\node[vertex,label=left:$u$] at (u) {};
\node[vertex,label=right:$v$] at (v) {};
\node[vertex,label=left:$x'$] at (x) {};
\node[vertex,label=right:$y$] at (y) {};
\node[vertex,label=below:$z$] at (z) {};
\coordinate (p) at (8,1.75);\coordinate (q) at (12.74,1.75);
\coordinate (r) at (7.47,1.00);\coordinate (s) at (8.42,.22);
\coordinate (w) at (12.32,.22);\coordinate (t) at (13.27,1.00);
\draw[blank] (p)--node[above] {$e$} (q);
\draw[barm,-{Stealth[length=3pt]},shorten >=2pt]
 (p)--node[left] {$b$} (r);
\draw[barm,-{Stealth[length=3pt]},shorten >=2pt] (q)--(t);
\draw[othercolor,-{Stealth[length=3pt]},shorten >=2pt]
 (r)--node[below left] {$a'$} (s);
\draw[othercolor,-{Stealth[length=3pt]},shorten >=2pt] (t)--(w);
\draw[erased] (s)--(8.10,-.52)--(9.10,-1.05)--(11.64,-1.05)--(12.64,-.52)--(w);
\draw[umberpath,dash pattern=on 4pt off 2pt,line width=1pt] (s)--node[above] {$f$} (w);
\foreach \pt in {p,q,r,s,w,t}{\node[vertex] at (\pt) {};}
\foreach \xx/\yy in {8.10/-.52,9.10/-1.05,11.64/-1.05,12.64/-.52}
 {\node[vertex,fill=umberpath] at (\xx,\yy) {};}
\end{tikzpicture}
\caption{At left the dashed assignment completes a virtual square. Its two
teal arms communicate through the three real $b$-resources at $x',z,y$.
At right the two surviving alternating arcs from $e$ force the endpoints
of $f$. An erased cycle through $f$ is drawn in umber. Its vertices can
meet the surviving arcs, but every edge of that witness was erased.}
\label{fig:inspection}
\end{figure}

\Needspace{12\baselineskip}
\part{Path and cycle erasure}
\section{Simultaneous erasure and mixed squares}\label{sec:erase}

\subsection{The coloring host and its short conflicts}
Let $\cG$ be the $r$-uniform ground hypergraph, with degree at most $D$ and pair codegree at
most $m_0$. A simple graph has $r=2$, $m_0=1$. Each edge $e$ is a job. An assignment $(e,c)$
uses $e$ and the resources $(v,c)$ for $v\in e$, so $s=r+1$. The latter resources have degree at
most $D$. Two jobs have codegree zero, a job and a color resource have codegree at most one, and
two distinct color resources have codegree at most $m_0$. In particular (H2) holds with
$\beta=1/2$ for large $D$.

\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Application & Ground host & $Q$ & Choices at $e$\\
\midrule
Edge lists & simple graph & $\lceil\alpha D\rceil$ & $Q$ original entries\\
Total coloring & simple graph & $\lceil\alpha D\rceil$ & $[Q]\setminus\{\phi(u),\phi(v)\}$\\
Berge coloring & $r$-uniform & $\lceil\alpha D\rceil$ & $[Q]$\\
Partial lists & $r$-uniform & $(r-1)D$ & $Q$ original entries\\
\bottomrule
\end{tabular}
\end{center}
For edge lists take $\alpha=1+\min(E/2,1/4)$. For $D\ge 2/E$, the ceiling fits in
$\lfloor(1+E)D\rfloor$. For the two common-palette completions put $E_0=\min(E,1/2)$ and
$\alpha=r-1+E_0/4$. In the total case a greedy proper vertex coloring $\phi$ in
$[D+1]\subseteq[Q]$ gives exactly $Q-2$ choices per job $uv$. This verifies (H1) with the actual
job degrees $d_e$ and, for example, $\delta_0=1/8$ for large $D$. We may take $C_0=2$ for the
graph lists and $C_0=r+1$ in the other coloring cases. Choice of a new label below always comes
from one specified edge after its geometry has been chosen.

Fix a multiple of six $g\ge6$. For $J=\{4,6,\ldots,g-2\}$ forbid the assignments of alternating
Berge cycles of ranks in $J$. For total coloring also forbid the forced patterns on cycles of
length $3m<g$. Indeed, the vertices and intervening edges on a proper three-color total cycle
form a word in which every three consecutive letters differ. Each letter repeats three places
later, so the cycle length is a multiple of three, the vertices run through the triple in order,
and every edge has the third color missing at its ends. Call the cycle \emph{rigid}. An oriented
edge in a fixed partial total coloring determines its triple and the next required edge color.
Properness forces every continuation. Hence distinct fully colored rigid cycles are
edge-disjoint. An edge with a color outside the vertex palette precludes rigidity.

Retain just the inclusion-minimal compatible forbidden sets, identifying duplicates. This gives
(C1) and excludes precisely the short violations in a proper coloring. For the pin counts, an
edge with prescribed entrance has at most $r-1$ exits. A positive gap of length $u$ between two
fixed distinct junctions has at most
\begin{equation}\label{eq:gap} m_0[(r-1)D]^{u-1}\end{equation}
fillings, by growing to the last edge and closing through two fixed vertices. Order and orient
pins in boundedly many ways, allowing $r(r-1)$ junction choices at a pinned edge. One pin of an
alternating cycle gives $O_{g,r,m_0}(QD^{j-2})$ choices. For $2\le b<j$ pins and $u$ positive
gaps their total length is $j-b$, giving exponent $j-b-u$. With both colors known, $u\ge1$. With
only one known color, $u=b$ and the unknown label costs at most $Q$, giving exponent $j-2b+1\le
j-b-1$. On a rigid graph cycle the geometry determines every color. The bounds with one and with
$b$ pins are $D^{j-2}$ and $O_g(D^{j-b-1})$, respectively. On a triangle containing $uv$, the
third vertex $w$ fixes $\phi(w)$ and both assignments $(uw,\phi(v)),(vw,\phi(u))$. Thus
(C2),(C3) hold for large $D$ and (C4),(C5) are vacuous.

\emph{Common links.} In a simple graph the $j-1$ jobs in a petal form a path, and its endpoints
force the missing job. On an alternating cycle the label of smaller multiplicity in the petal is
the missing label. On a rigid cycle the fixed vertex colors force it. If both types occur at one
rank then $6\mid j$, and deleting one entry of a rigid pattern still leaves three edge colors,
distinguishing the types. Thus distinct graph assignments have disjoint links. Together with the
preceding integer-power bounds this verifies the sharper $D^{-1}$ inspection estimate of
Lemma~\ref{lem:prune} for simple graph lists. For a linear $r$-graph the common alternating
links of distinct blocks have size $O_{g,r}(QD^{j-3})$. To see this, write $x=(e,c)$ and
$y=(f,b)$. The petal determines the missing color. If $e\ne f$, at least one junction on $f$ is
a point $z\in f\setminus e$, since the two junctions are distinct. A petal edge in the cycle
through $e$ contains $z$. If adjacent to $e$, its entrance on $e$ together with $z$ determines
that edge, and the remaining return gap costs $O(D^{j-3})$. If nonadjacent, first choose the
edge at $z$ in at most $D$ ways. The two remaining positive gaps cost $O(D^{j-4})$. The choices
of positions and junctions are bounded and the free color costs at most $Q$. This proves the
zero-partner condition in each linear case. For general bounded-codegree hosts we use the
augmented real process.

For the arbitrary graph lists the one-pin bound is in fact $QD^{j-2}$ at each even rank.
Orienting the root once leaves a simple return path, whose first edge supplies the second color.
Hence $\Lambda_j=1$ for $j\in J$ and zero otherwise, and $\sum_{j\in
J}\alpha^{-(j-2)}\le1/(\alpha-1)$. The safe density from Theorem~\ref{thm:meta}(c) is available
with
\[
 h_\alpha=(a/2)^2e^{-10/(\alpha-1)},\qquad 0<\sigma\le h_\alpha/64.
\]
For a job $uv$, a safe label is missing at both ends after removing its own entry and closes no
alternating $u,v$-path off $uv$ of length $j-1$, $j\in J$.

\subsection{Rooted moments before erasure}
Let $\Phi$ be the partial coloring induced by $M_R$. In the three surplus regimes set
$\rho=(\alpha^{-1}+(r-1)^{-1})/2$. For partial list colorings at $Q=(r-1)D$ set $\rho=(1-\xi/2)/(r-1)$. Put
\begin{equation}\label{eq:scales}
 \begin{gathered}
 p_*=\rho/D,\qquad \lambda=(r-1)\rho<1,\qquad
 L=16\lceil(\log D)^2/16\rceil,\\
 k=\lceil100(\log D)^3\rceil,\qquad
 M=100k(L+4),\qquad C_k=\binom{2k}{2}.
 \end{gathered}
\end{equation}
Here $L,L/2,L/8$ are even. Any $k$ records used below specify at most $M$ assignments and
vacancies in total, since a record contains at most two traversals of length at most $2L+2$ and
a bounded number of extra edges. We have $M=O((\log D)^5)\le D^\theta$ eventually. For any
required fixed vacancy tolerance $\eta$, the surplus cases take $\xi,\zeta$ small enough that
the final joint probability of a compatible union of $f$ assignments and $b$ vacant jobs is at
most $p_*^f\eta^b$, by~\eqref{eq:joint}. For the partial coloring we use only the pin bound. Write
$\gamma D$ for an allowed initial blank degree. Applying~\eqref{eq:trajectory} to the jobs
incident with a fixed vertex gives this bound with stretched-exponential failure probability
when $\xi,\zeta,\omega_0$ and the job-degree loss permit it.

Let $Z_v$ count distinct unordered pairs on alternating cycles of lengths in $[g,L]$ with an
edge containing $v$, including off-junction incidences. In a graph it counts the cycles
themselves, since one pair induces maximum degree two. For total coloring let $Z_v^{(3)}$ count
rigid cycles through $v$ in that interval. Let $\cP_v(n)$ consist of the unordered color pairs
on simple alternating Berge paths of length $n$ from $v$. For a simple graph and distinct $x,y$,
let $X_{xy}(m)$ be the number of alternating $x,y$-paths with lengths between $m$ and $2L+2$.
\begin{lemma}[Rooted counts]\label{lem:counts}
In the simple graph list case, uniformly for $2\le m\le2L+2$,
\begin{equation}\label{eq:paths}
 \EE X_{xy}(m)^k\le\left[4D\sum_{j\ge m}\rho^j+o(D)\right]^k,\qquad
 \EE Z_v^k\le\left[4D\sum_{j\ge g}\rho^j+o(D)\right]^k.
\end{equation}
In all cases, for fixed $z>0$ and sufficiently large fixed $g$ the probabilities of $Z_v>zD$
and, where applicable, $Z_v^{(3)}>zD$ are at most $10^{-k}$. For $n\in\{L,L/2,L/8\}$,
\[
                       \Pr(|\cP_v(n)|>201 k^2)\le10^{-k}.
\]
\end{lemma}
\begin{proof}
In a $k$-tuple retain the positions which introduce a previously unused color. For a realized
pair choose a witness by a fixed ordering. At an omitted position there are at most $C_k$
remembered pairs. A fixed pair in a graph gives at most two paths between specified ends or one
cycle at a given vertex. Thus the omitted multiplicity is at most $2C_k$ for $X$, and $C_k$ for
pair counts. If $A_0$ bounds the total weight of the extensions at each retained position, the
moment is at most $(A_0+C_k)^k$ (with $2C_k$ for $X$). Indeed for a given set of retained
positions bound the multiplicity of omissions in each realization, then apply~\eqref{eq:joint}
once to the entire prescribed union, charging $p_*$ per new assignment. Summation over the
positions gives the binomial formula.

For a cycle through an edge at $v$ with two new labels, choose that edge in at most $D$ ways,
its junctions in $r(r-1)$ ways, and fill the return by~\eqref{eq:gap}. Two geometrically
specified edges supply lists. The extension weight is at most
\[
              r(r-1)m_0 C_0^2 D\sum_{j\ge g}\lambda^{j-2}.
\]
With one new label and no shared assignment, replace $Q^2$ by $4kQ$, giving $O(k)$ in total. For
$b\ge1$ shared assignments, all are on the remembered parity. Drop the root, fix their
positions, prefix assignments and junctions in $(r^2 Mj)^b$ ways, and allow $2j$ initial
orientations and starts. The $b$ positive gaps have at most $m_0^b[(r-1)D]^{j-2b}$ fillings.
With $j-b$ new pins and at most $4kQ$ labels the bound is
\[
            8jkQ(CML/D)^b\lambda^{j-b},\qquad C=r^2(1+m_0).
\]
Summed over $g\le j\le L$ and $1\le b\le j/2$ this is polylogarithmic in $D$. For simple graphs
the first calculation sharpens to $D^{j-1}Q^2p_*^j\le4D\rho^j$ at length $j$, by starting at $v$
and forcing the last edge. Rigid cycles at $v$ in any realization are edge-disjoint. One has
total weight at most $\sum_{j=g}^L D^{j-1}p_*^j=O(D^{-1})$, as its colors are forced by the
fixed vertex pattern. More than $zD$ give at least $(zD/2)^k$ ordered disjoint witnesses. Their
union pays the product of the single-cycle weights. This proves the cycle assertions by Markov,
taking $g$ to make the first base below $zD/20$.

For $X_{xy}(m)$ the two-new-label geometry has the same bound $4D\rho^j$. A disjoint extension
with one new label costs $O(kQ/D)\rho^j$. For $b\ge1$ shared assignments, place and orient them
in $(2Mj)^b$ ways. The fixed endpoints and pins delimit at least $\max(1,b-1)$ positive gaps,
since the internal gaps are positive and one pin cannot fill a path of length at least two.
Closing each gap saves one free vertex. The extension at $j,b$ is at most
\[
       O(kQ)(2Mj)^b D^{-\max(1,b-1)}\rho^{j-b}.
\]
For $b=1,2$ the sum is polylogarithmic. For $b\ge3$ drop $\rho^{j-b}$ and sum a geometric series
with ratio at most $2M(2L+2)/D=o(1)$. The total and $2C_k$ are $o(D)$.

For paths from a single vertex, an extension without shared assignments costs
$O(Q^2)\lambda^n=o(1)$. For $b\ge1$ remembered pins there are $(Mn)^b$ choices of their
locations and prefix assignments, and at most $[r(r-1)]^b$ choices of junctions. Close the $b-1$
internal positive gaps by~\eqref{eq:gap}, grow the outer gaps from one end each, and allow a
zero outer gap. Before label choices this gives at most
\[
            [r(r-1)]^b m_0^{b-1}[(r-1)D]^{n-2b+1}
\]
fillings for specified locations and pins, including their junction choices. Since $n$ is even,
$b\le n/2$ and $(r-1)^{n-2b+1}\rho^{n-b}\le\lambda^{n/2}$. Allowing $2Q^2$ labels and paying for
$n-b$ new assignments, the sum is at most
\[
       O_r(Q^2ML)\lambda^{n/2}\sum_{b\ge1}(CML/D)^{b-1}=o(1).
\]
The decay holds down to $n=L/8$. Markov at $201k^2$ and $C_k<2k^2$ finish the proof.
\end{proof}

\subsection{Erasing whole witnesses}
Make every decision from $\Phi$ and erase the union of all marked jobs to obtain $\Phi_1$. Mark
every edge of every alternating cycle of length in $[g,L]$. For total coloring mark also all
rigid cycles in that interval. In the graph list and both hypergraph edge-list or edge-palette
applications mark all edges of every alternating $L$-path. In the hypergraph applications mark
in addition any edge $b$ of color $c$ with $c$ in a pair of $\cP_x(L)$ for some $x\in b$. These
last two rules can be imposed together. In particular, the interior of a witnessing path and an
edge attached at its start are both erased. Total coloring uses just the two cycle rules at this
stage.

A displayed vertex of an $L$-path can follow at least $L/2$ edges in one direction. From a
vertex on its $i$th edge which is nowhere displayed, use that edge and the longer tail, of total
length $1+\max(i-1,L-i)$. If an extra edge $b$ of the pair is incident at the start and absent
from the path, its color differs from the first edge color by properness. A vertex of $b$ on the
displayed path can follow a longer side. From a vertex of $b$ nowhere displayed one can prepend
$b$ at the start. Additional incidences do not repeat a displayed vertex. Thus every vertex of
every path-rule deletion sees its pair in $\cP_v(L/2)$. The same extraction on a segment of
length $L/2-1$ gives at least $L/8$ steps from a vertex of any segment edge for large $L$.

A color pair accounts for at most two incident edges at $v$, even at a nondisplayed incidence on
a cycle edge. On the good rooted bounds the new maximum blank degree satisfies
\begin{equation}\label{eq:erase}
 \dbl\le\gamma D+2zD+
 \begin{cases}2zD,&\text{total coloring},\\402k^2,&\text{the three path-erasure cases}.\end{cases}
\end{equation}
Every longer alternating cycle in the latter cases contains a simple $L$-path. There are no
all-old bichromatic cycles of the forbidden lengths, and surviving alternating runs have length
less than $L$. In total coloring all surviving bichromatic and rigid cycles have length greater
than $L$.

\subsection{A common certificate for the opposite blank}
Fix a prospective blank job $e$. A mixed square uses two distinct entrances on $e$, two
surviving arms of the same side color, and an opposite blank $f$ through distinct arm exits. The
four junctions are distinct. Let $S_e$ count its distinct side labels, setting $S_e=0$ if the
root is colored. A given side label determines the arm at a given entrance. The number of
opportunities per label is at most
\[
               \Ksq=r^2(r-1)^2m_0 ,
\]
equal to four as an upper bound for a simple graph, where in fact a side label determines the
unique unoriented square at a fixed edge. With $e,f$ fixed, only $O_{r,m_0}(1)$ realized side
colors are possible, since each arm goes through a specified vertex from each edge.

We use the following calculation both for square arms and for longer surviving arcs. The
preceding record stores its colored assignments, initial vacancies and all vertices of its
recorded portions. Each type of name occurs $O_r(M)$ times. Suppose the new opposite $f$ is
disjoint from the preceding vertex set (including $e$) and the current old portion consists of
surviving assignments. A witness erased with $f$ contains none of the surviving arms, since we erase every
edge of the witness. Prescriptions already in the record have already been charged.
The additional weight for certifying that $f$ is blank is at most
\begin{equation}\label{eq:del}
 B_{\rm del}=
 \begin{cases}
 \displaystyle\eta+8\sum_{j\ge g}\rho^j+o(1),
          &\text{simple graph lists},\\[3pt]
 \displaystyle\eta+2r(r-1)m_0 C_0^2\,\lambda^{g-2}/(1-\lambda)+o(1),
          &\text{common-palette completions}.
 \end{cases}
\end{equation}
To prove this, an original vacancy adds one new job at cost $\eta$. Otherwise choose an erasure
witness by a fixed order. A cycle through $f$ meeting no recorded assignment costs, including
$f$, at most $r(r-1)m_0 Q^2[(r-1)D]^{j-2}p_*^j$. In a graph the bound
$2Q^2D^{j-2}p_*^j\le8\rho^j$ suffices. Rigid cycles have their labels fixed by the geometry. The
factor two in the second bound allows both kinds of cycle. A long-rule witness gives a segment
of $n'=L/2-1$ edges starting at a vertex of $f$ and avoiding $f$, with the color of $f$ in its
pair. If $f$ occurs on the path, take a longer tail from it. For an attached edge use the start
of its witnessing path. With no shared pin its weight, including $f$, is
$O_r(Q^2p_*\lambda^{n'})=o(1)$.

If the traversal shares an earlier assignment, start just beyond $f$ and \emph{stop at the first
shared assignment}. Store the assignment on $f$, the new portion and the identity and junction
of this earlier pin. The pin fixes one color, leaving $O(Q)$ choices from an edge of the other
parity after the geometry is specified. For a rigid witness the oriented pin fixes the triple.
Between a vertex of $f$ and the pin there are $u\ge1$ new edges, since a shared first edge would
meet $f$. Closing this gap by~\eqref{eq:gap} and paying for $f$ gives, on summing over
distances,
\[
 O_{r,m_0}(M Qp_*^2)\sum_{u\ge1}\lambda^{u-1}
       =O(M/D)=o(1).
\]
A vertex of the preceding record may be visited before the first shared assignment. All
assignments before that pin still pay in full. This proves~\eqref{eq:del}.

For each realized ordered tuple fix one geometric witness whenever a choice is needed. Surviving
old portions have fresh assignments by the label or arm restrictions below. Every colored
witness, including its unstored tail and the segment at an attached edge, consists entirely of
erased edges. It is thus edge-disjoint from all surviving portions, including those recorded
later. A stopped traversal pays only for new pins. A new certified original vacancy cannot be
colored in any other part of the tuple. For compatible records the product is exactly
$p_*^{|\bigcup F_i|}\eta^{|\bigcup H_i|}$. Inconsistent records contribute zero. Each stored
geometry and its surviving colors recover the ordered object without its discarded tail.
Applying~\eqref{eq:joint} once to this union justifies the multiplication without a conditional
probability assertion.

\begin{lemma}[Mixed squares]\label{lem:squares}
For the common-palette completions put
\[
 H_*=100(1+m_0)^2(r+1)^8(1+C_0)^4 .
\]
For fixed $w>0$, if $H_*\eta$ and $H_*\lambda^{g-2}/(1-\lambda)$ are below $w/200$, then
$\Pr(S_e>wD)\le10^{-k}$. For simple graph lists it suffices for $\Pr(S_e>\sigma D/64)\le10^{-k}$
that $C_h B_{\rm del}<\sigma/(64\cdot40)$ for large $D$, where $C_h=10+4\sum_{j=4}^h j$ and
$h\ge6$ is fixed.
\end{lemma}
\begin{proof}
Record $k$ distinct realized side labels successively. Exclude an arm having a vertex other than
its entrance in $e$ or in the prefix, and exclude an already named opposite. Each excluded point
with a fixed distinct entrance determines at most $m_0$ arms. Together with the fixed-opposite
bound this loses $O_{r,m_0}(M)$ realized labels per position. Thus an excess over $bD$, for the
stated threshold $b$, gives at least $(bD/2)^k$ ordered records. The two fresh arms and their
common color have total weight at most $\Ksq QD^2p_*^2\le\Ksq C_0D$. In a simple graph the arms
of an oriented $e$ determine both exits and the bridge, giving the sharper $QD^2p_*^2\le2D$.

An opposite meeting a named vertex $z$ (including a vertex of $e$) is exceptional. Both arm
exits are fresh, so $z$ is distinct from them. Choose the first arm and exit in $O_r(D)$ ways,
the opposite through this exit and $z$ in at most $m_0$ ways, and the second arm between a
designated exit and entrance in $O_r(m_0)$ ways. Record the square alone. Summing $O_r(M)$
choices of $z$, its weight is $O_{r,m_0}(MQDp_*^2)=o(D)$. In every other record
use~\eqref{eq:del}. The constant $H_*$ dominates the coefficients after multiplication by the
arm base, and $C_h$ dominates the sharper graph coefficient. Thus the total extension weight is
below $bD/20$ eventually. Divide the $k$-fold upper sum by the lower count of ordered records.
\end{proof}

\subsection{Two blanks in a graph cycle}
Use all list entries missing at both ends of each blank of $\Phi_1$ when counting obstructions.
Orient a blank root $e$ and prescribe its color and the companion color. Trace the required old
color from each end whenever present. It forces the next edge by properness, and a blank at that
vertex cannot take this required color while an old edge carries it. With just one further blank
$f$, the first stops determine its two endpoints, its edge and its color. In a simple graph
there is at most one feasible cycle per ordered pair at $e$. The first label has at most $Q$
choices. At least one neighbor of $e$ on the cycle is old, giving at most $2D$ realized
possibilities for the companion.

Put $C_X=100/(1-\rho)$. By~\eqref{eq:paths}, $X_{xy}(2)\le C_XD$ except with probability
$10^{-k}$ for each fixed pair at distance at most two. If $f$ is adjacent to $e$, there are at
most $2\dbl$ choices for $f$. Its old path joins the two noncommon endpoints, has length at
least two, and fixes both labels. Thus the adjacent count is at most $2\dbl C_XD$ on these
bounds. Opposite-blank squares contribute an equality event for each old side label. In a
nonsquare both colors occur on the surviving portion. Write $N_e(I)$ for the number of feasible
labeled cycles with disjoint blanks and length in $I$, omitting squares.
\begin{lemma}[Two disjoint blanks]\label{lem:holes}
Put $b_0=\sigma^2/256$ and fix an even $h\ge6$ with
$4\sum_{j\ge h}j\rho^{j-2}<b_0/40$. If $g\ge h$ and $C_h B_{\rm del}<b_0/40$ for large $D$, each
of $N_e([6,h))$ and $N_e([h,\infty))$ exceeds $b_0D^2$ with probability at most $10^{-k}$.
\end{lemma}
\begin{proof}
A surviving run has length less than $L$, so two blanks bound the cycle length by $2L$. Record
$k$ obstructions, each with both labels absent from the preceding record. By uniqueness, a
remembered label in either position excludes at most $Q+2D$ realized obstructions. An excess
thus yields at least $(b_0D^2/2)^k$ ordered choices, since $M(Q+2D)=o(D^2)$.

For $j\ge h$ the cycle and other blank position have at most $jD^{j-2}$ geometries through the
oriented root. Two geometrically specified old edges supply the labels, and all $j-2$ surviving
assignments are new. The extension sum is at most $4D^2\sum_{j\ge h}j\rho^{j-2}<b_0D^2/40$,
regardless of the reason for the blank. For $6\le j<h$ the corresponding base is at most
$C_hD^2$. If $f$ touches a previously named vertex, prescribing that vertex and its position on
the path off $e$ gives $O_h(MD^{j-3})$ geometries by splitting at the specified vertex. It is
internal since $f$ misses $e$. Paying for the fresh labels and the $j-2$ assignments gives
$O_h(MD)=o(D^2)$. Store only the old portion and geometry in this case. In the other records
multiply the old base by~\eqref{eq:del}. In either length range the $k$-fold sum divided by the
lower count is at most $10^{-k}$ for large $D$.
\end{proof}

\subsection{One simultaneous outcome}\label{sec:local}
Group all independent real randomness at each ground job into one tape. Forbid a local failure
of the required initial blank-degree, retained-degree, safe-choice, rooted-path, cycle or square
bounds, grouping a bounded number of tests at each vertex, edge or close pair as appropriate.
The graph list case uses the two-blank tests as well. The inspection sample has already been
integrated out in~\eqref{eq:safe}. Each event has probability $O(10^{-k})+\exp(-D^{\Omega(1)})$
under the parameter choices in the applications.

A graph two-blank cycle uses at most $2L$ edges. Reading the erased status of each edge or its
endpoint availability requires at most another $L+O(1)$ steps. The original incidence factors,
pruning, partner tests, calendar coefficients and selection decisions all read a bounded
additional ground radius, since $g,R,r$ are fixed. A ball of radius $4L+O(1)$ about a designated
endpoint therefore supports each event. For $r>2$ the only post-erasure tests used are squares,
whose four edges require at most $L+O(1)$ steps even for a long-path witness. All other tests
there are also supported in $L+O(1)$. The ground adjacency graph has degree at most $(r-1)D$.
Consequently the overlap degree is at most $D^{8L+O(1)}$. In graphs a polynomial factor covers
centers of all types. For $r>2$ use $((r-1)D)^{2L+O(1)}\le D^{8L}$. Disjoint tapes give
independence from the whole family of nonneighbors. Since
\[
 \log(10^{-k}D^{8L+O(1)})
 \le(8-100\log 10+o(1))(\log D)^3\longrightarrow-\infty,
\]
and every fixed power $D^\kappa$ dominates $(\log D)^3$, the symmetric local lemma gives a
single real outcome passing all tests, independently of host order and alphabet size.

Indeed, for event probability at most $p_0$ and dependency degree $N_0$ with $4p_0(N_0+1)\le1$,
take $x=1/[2(N_0+1)]$. Induct on the number of avoided events to bound the conditional
probability of one more by $x$. Separate the conditioning on its nonneighbors, which costs
nothing in the numerator. Avoiding the at most $N_0$ neighbors then has conditional probability
at least $(1-x)^{N_0}\ge1/2$ by induction and the chain rule. With no neighbors independence
suffices. Multiplication of the avoidance probabilities proves the assertion.

\Needspace{12\baselineskip}
\part{Applications and correspondence barriers}
\section{Completing arbitrary acyclic edge lists}\label{sec:finish}
\subsection{The dependency order}
Choose $\alpha,\rho,a$ from Section~\ref{sec:erase}, followed by
\[
 \sigma=h_\alpha/64,\quad C_X=100/(1-\rho),\quad
 r_0=\frac{\sigma^2}{10^5(1+C_X)},\quad b_0=\sigma^2/256 .
\]
One may take any smaller fixed positive $\sigma$. Choose $h$ from Lemma~\ref{lem:holes}, then
$C_h$. Set $\gamma=r_0/8$, $z=r_0/32$ and
\[
 B_0=\min\{\sigma/(64\cdot40),b_0/40\},\qquad \eta=B_0/(4C_h).
\]
Choose a multiple of six $g\ge h$ such that
\[
 4\sum_{j\ge g-1}\rho^j<\sigma/20,\quad
 4\sum_{j\ge g}\rho^j<z/20,\quad
 C_h\Bigl(\eta+8\sum_{j\ge g}\rho^j\Bigr)<B_0/2.
\]
Only now choose $\xi<\min(1/8,\gamma/16,\eta/16)$, $\zeta=\xi/8$, the calendar, the sampling
exponents and finally the degree threshold. In~\eqref{eq:trajectory} choose $\omega_0<\gamma/8$.
The strict inequalities absorb the uniform error terms. In particular~\eqref{eq:paths} gives
$X_{uv}(g-1)\le\sigma D$ with failure probability at most $10^{-k}$, and~\eqref{eq:erase} gives
$\dbl\le r_0D$. The rank-independent density in Theorem~\ref{thm:meta}(c) is what permits this
order.

Fix the simultaneous real outcome of Section~\ref{sec:local}. Deletion preserves all endpoint
availability and short-cycle safety from $\Safe(e)$. From each newly or initially blank $e=uv$
discard also any color closing a one-blank cycle of length at least $g$ in $\Phi_1$. The old
return path has length between $g-1$ and $L-1$, occurred in $\Phi$, and fixes the required root
color. At most $X_{uv}(g-1)\le\sigma D$ entries are lost. Thus at least $4\sigma Q-\sigma
D\ge3\sigma D$ remain, enough for a menu of exactly $q=\lceil\sigma D\rceil$ on every blank.

\subsection{A variable avoidance inequality}
For each event $B$ in a finite family of bad events on independent variables, choose a
\emph{nonempty} support $V_B$, a set of variables that determines $B$.
If for some $\omega>1$ each variable $e$ satisfies
\begin{equation}\label{eq:charge}
                     \sum_{B:\, e\in V_B}\omega^{|V_B|}\Pr(B)\le\omega-1,
\end{equation}
there is positive probability of avoiding every event. This variable form of the local lemma
is related to the cluster-expansion criterion~\cite{bfps}. Write $P(A)$ for the probability that no event supported
inside $A$ occurs. Induct on $|A|$ to show $P(A)\ge P(A\setminus\{e\})/\omega$. An outcome counted by $P(A\setminus\{e\})$ and lost from $P(A)$ realizes some
$B$ with $e\in V_B\subseteq A$ and avoids every event supported in $A\setminus V_B$.
For each such $B$ this costs at most $\Pr(B)P(A\setminus V_B)$ by independence. By induction $P(A\setminus
V_B)\le\omega^{|V_B|-1}P(A\setminus\{e\})$. Summing and using~\eqref{eq:charge} proves the
assertion, since nonempty supports give $P(\varnothing)=1$. We use this same inequality for the fresh palette and for
recoloring.

\begin{proof}[Completion of Theorem~\ref{thm:list}]
If there are no blanks, the coloring is already complete and acyclic. Otherwise draw
independently and uniformly from the $q$ entries on each blank. Every remaining obstruction
involves a blank and hence has nonempty support. Set $\omega=2$ in~\eqref{eq:charge}.
Fix a blank root $e$. We bound its charges as follows.
\begin{enumerate}
\item An incident equality can involve only two blanks. An adjacent
pair agrees with probability at most $1/q$, even with unequal menus.
Its contribution over at most $2\dbl $ other edges is at most $8\dbl /q$.
\item There are no all-old or one-blank obstructions. Opposite blanks
in a square need only agree. For each old side label their charge is
at most $4/q$, giving $4S_e/q$ at the root.
\item The remaining two-blank obstructions each prescribe both entries
and cost at most $q^{-2}$. Their charge is at most
$4(2\dbl C_XD+2b_0D^2)/q^2$ by the adjacent count in Section~\ref{sec:erase} and Lemma~\ref{lem:holes}.
\item For $m\ge3$, orient $e$ once and choose its color in $q$
ways. If the next edge is old, its color can be chosen in at most $D$
ways. With the two labels fixed, a required old edge, whenever
present, must be followed. Each of the first $m-2$ further blanks
is chosen at its first missing required color in at most $\dbl $ ways.
To locate the last blank, trace from the current end and backwards
from the other end of $e$ to the first missing colors. The two stops
fix the only possible bridge in a simple graph. If instead the next
edge is blank, choose it in at most $\dbl $ ways and its color in at most
$q$ ways. There are $m-3$ further nonclosing blank choices. The
same bridge test applies, including to an all-blank cycle. A trace
that repeats a vertex or reaches a wrong endpoint yields no new
cycle. The old run cap guarantees finite traces. Thus the number
of labeled obstructions is at most $(qD+q^2)\dbl ^{m-2}$. Each has
$m$ distinct prescribed variables, giving total charge over
$m\ge3$ at most $4(1+D/q)\sum_{m\ge3}(2\dbl /q)^{m-2}$.
\end{enumerate}
With $S_e\le \sigma D/64$, the four charges sum to at most
\[
 \frac{8r_0}{\sigma }+\frac1{16}
 +\left(\frac{8r_0C_X}{\sigma ^2}+\frac1{32}\right)
 +4(1+1/\sigma )\frac{2r_0/\sigma }{1-2r_0/\sigma }<0.095 .
\]
Indeed $0<\sigma <1$ gives $8r_0/\sigma ,\,8r_0C_X/\sigma ^2\le8/10^5$ and the
last term is at most $16/(10^5-2)$. The avoidance induction gives a
complete proper coloring with every bichromatic cycle excluded.
Every choice came from its edge list. This proves Theorem~\ref{thm:list}
and hence both cycle-length cutoffs in Corollary~\ref{cor:cutoff}.
For its girth assertion take $g_E=g$. A short conflict of rank $j\in J$ would require an
actual $j$-cycle in $G$, where $4\le j\le g-2$. At girth at least $g$ there are no such
conflicts. Dropping these empty rank classes therefore leaves the list host and all its
pruning and inspection tests unchanged. Erasure and completion still handle the longer cycles.

\end{proof}
\subsection{Resampling the completion}
The same estimates also give the Moser--Tardos algorithm~\cite{mt} on the fixed
blank menus. While a bad event is present, choose the first such event
in a fixed order and redraw its variables. Here is a direct termination
argument. Put $w_B=2^{|\supp B|}\Pr(B)$ and let $\Gamma^+(B)$ consist
of the events sharing a variable with $B$, including $B$. For any
resampling of $B$, start a tree at that occurrence and scan the earlier
resamplings backwards. Attach an occurrence to a deepest existing node
with overlapping support, breaking ties by a fixed rule. Skip an
occurrence that has no such node. Children have distinct event labels, since a repeat would have attached
at greater depth.

Give each blank an infinite table of independent uniform entries from its
own menu. For a fixed resulting tree, order its occurrences of each
variable by decreasing depth. Any earlier resampling of that variable
before a node's occurrence was included deeper than the node. The table
entry read at the node is thus indexed by its number of deeper
occurrences of that variable, starting at zero. Different nodes test
disjoint table entries, so this tree occurs with probability at most
the product of its event probabilities. Successive resamplings of $B$
have distinct trees, since they include all earlier occurrences of $B$.
For a root $B$ the sum of product weights of trees of depth at most $n$
is at most $w_B$, by induction on $n$, since summing over the distinct child
labels costs at most
\[
 \Pr(B)\prod_{C\in\Gamma^+(B)}(1+w_C)
 \le \Pr(B)\exp(0.095\,|\supp B|)\le w_B .
\]
Thus the expected number of resamplings is at most $\sum_B w_B<\infty$.
This also proves termination with probability one.

\subsection{A direct vertex-flagging reduction at logarithmic girth}\label{sec:flags}
Why attach the reserve to vertex--label pairs? Two simpler ways of selecting reserve
colors illustrate the difficulty.

A global three-way partition of $[3Q]$ has a part containing an entire list when every
$Q$-subset is represented. Failure already occurs on a cycle of exactly $2^D$ edges for
$Q=\lceil\alpha D\rceil$, $1<\alpha\le5/4$. To see this, assign independent random $Q$-subsets
of an alphabet of $N=12Q^2$ labels. For a fixed partition, a list misses its smallest part with
probability at least $(2/3-1/(12Q))^Q\ge(7/8)(2/3)^Q$, so the probability that some partition
makes every list meet all three parts is at most $3^N\exp[-(7/8)2^D(2/3)^Q]<1$ for large $D$. A
disjoint $D$-star gives maximum degree exactly $D$.

In the unrestricted-reserve recoloring calculation of Bernshteyn~\cite{bern,lcl}, switch with
probability $u$ to a uniform reserve of size $q_3$ containing all working colors. Contraction of
the additive continuation bound $\omega(1-u+uD/q_3)$ requires $\omega-1<\omega u(1-D/q_3)$. But
incident equalities at two full-degree ends alone charge $2(D-1)\omega^2(2u-u^2)/q_3$, exceeding
this slack for $D<q_3\le5D/4$ and large $D$. For $q_3\le D$ even the continuation bound fails to
contract.

At girth at least $C_E\log D$, the acyclic problem admits a direct
reduction to proper asymptotic list edge coloring. Write
$\epsilon=\alpha-1$ and $t_0=\epsilon/[8(1+\epsilon)]$. Independently
flag each vertex--label pair with probability $t_0$. At $uv$, work
with colors unflagged at both ends, and reserve colors flagged at both.
The two counts individually have binomial means $Q(1-t_0)^2\ge
(1+3\epsilon/4)D$ and $Qt_0^2$. Their lower tails and the local lemma
just proved, with at most $2D-2$ neighbors, give simultaneous working
lists of size $\lceil(1+\epsilon/2)D\rceil$ and reserve menus of size
$q_3=\lceil cD\rceil$, $c=t_0^2/2$. Apply Kahn's proper list edge coloring theorem~\cite{kahn}
to obtain a complete working coloring $\psi$. This reduction is independent of
the proof of Theorem~\ref{thm:list}.

Switch each edge to a uniform reserve color with probability $u=c/64$,
otherwise keeping its working color. Set $\omega=1+u/2$. At a vertex a
prescribed next color is either a working color on at most one incident
edge or a reserve color on at most $D$ edges. The flags make the
alternatives mutually exclusive. The total weighted continuation mass is
\[
 T_0=\max\{\omega(1-u),\,\omega Du/q_3\}\le1-u/2 .
\]
For an oriented root, summing the possible first colors with their
weighted probabilities costs $\omega$. For the second label the actual
incident menus and working colors supply at most $D(q_3+1)$ choices.
Growing a simple alternating walk, each next step then costs at most
$T_0$. Weighted event probabilities multiply on its distinct jobs.
All cycles of lengths at least $H$ charge at most
$\omega D(q_3+1)T_0^{H-1}/(1-T_0)$ per root. For
$H=\lceil C_E\log D\rceil$ with $C_E>8/u$ this is $o(1)$.
Incident equalities require two switches and charge at most
$2D\omega^2u^2/q_3<u/8$. For all large $D$ the two charges sum to at most $\omega-1$.
Inequality~\eqref{eq:charge} excludes all obstructions when the girth is at least $H$. The
vertex-flagging argument needs only a proper coloring of its working lists. Within this paper,
the existence of such a coloring also follows from Theorem~\ref{thm:list} at surplus
$\epsilon/2$.

\section{Asymptotic acyclic total coloring}\label{sec:total}
\subsection{Choosing a common-palette partial coloring}
Here and in the Berge completion use
\[
 \begin{gathered}
 C_r=128(1+m_0)(r+1)^4,\qquad C_0=r+1,\qquad
 \delta=(E_0/(16 C_r))^2,\\
 \gamma=\delta/4,\qquad z=w=\delta/[100(r+1)].
 \end{gathered}
\]
Choose $H_*\eta<w/200$, then a fixed multiple of six $g$ with
$H_*\lambda^{g-2}/(1-\lambda)<\min(w,z)/200$. Choose $\xi,\zeta,\omega_0$ sufficiently small for
the initial blank bound and vacancy base $\eta$, using $d_e/Q=1-O(1/Q)$. The constants
$\rho,\lambda$ are already fixed. Lemmas~\ref{lem:counts} and~\ref{lem:squares}, the deletion
estimate~\eqref{eq:erase}, and the simultaneous choice in Section~\ref{sec:local} give
$\dbl\le\delta D$ and at most $\Ksq\delta D$ mixed squares per blank job. Write $R_0$ for the
set of blank jobs. For total coloring $r=2$, $m_0=1$, $\Ksq=4$. Figure~\ref{fig:cycles} displays
the rigidity and the two kinds of mixed cycles used in the completion.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, dot/.style={circle,fill=inkblue,inner sep=1.55pt},
 old/.style={tealpath,line width=1.3pt},
 fresh/.style={umberpath,line width=1.2pt,densely dashed}]
\begin{scope}[xshift=-4.9cm]
\foreach \i/\ang in {0/30,1/90,2/150,3/210,4/270,5/330}
  {\coordinate (a\i) at (\ang:1.04);}
\foreach \i/\j/\lab in {0/1/c,1/2/a,2/3/b,3/4/c,4/5/a,5/0/b}
 {\draw[inkblue,thick] (a\i)--(a\j);
  \path (a\i)--(a\j) coordinate[midway] (mid);
  \node[text=umberpath] at ([scale=.68]mid) {\(\lab\)};}
\foreach \i/\ang/\lab in {0/30/a,1/90/b,2/150/c,3/210/a,4/270/b,5/330/c}
 {\node[dot] at (a\i) {}; \node at (\ang:1.34) {\(\lab\)};}
\end{scope}
\begin{scope}[xshift=-.2cm]
\coordinate (u) at (-1.04,.75); \coordinate (v) at (1.04,.75);
\coordinate (x) at (-1.04,-.75); \coordinate (y) at (1.04,-.75);
\draw[fresh] (u)--node[above,text=umberpath] {$e$} (v);
\draw[fresh] (x)--node[below,text=umberpath] {$b$} (y);
\draw[old] (u)--node[left,text=tealpath] {$a$} (x);
\draw[old] (v)--node[right,text=tealpath] {$a$} (y);
\foreach \p/\lab/\pos in {u/u/above left,v/v/above right,x/x/below left,y/y/below right}
 {\node[dot,label=\pos:{$\lab$}] at (\p) {};}
\draw[tealpath,thin] (-1.04,.17)--(-.75,.35);
\node[circle,inner sep=1.2pt,fill=tealpath] at (-.75,.35) {};
\end{scope}
\begin{scope}[xshift=4.58cm]
\coordinate (p0) at (-.86,.77);
\coordinate (p1) at (.86,.77);
\coordinate (p2) at (1.32,.02);
\coordinate (p3) at (.60,-.78);
\coordinate (p4) at (-.60,-.78);
\coordinate (p5) at (-1.32,.02);
\draw[fresh] (p0)--node[above,text=umberpath] {$e$} (p1);
\draw[old] (p1)--node[right,text=tealpath] {$a$} (p2);
\draw[fresh] (p2)--(p3);
\draw[old] (p3)--node[above,text=tealpath] {$a$} (p4);
\draw[fresh] (p4)--(p5);
\draw[old] (p5)--node[left,text=tealpath] {$a$} (p0);
\foreach \i in {0,1,2,3,4,5}{\node[dot] at (p\i) {};}
\end{scope}
\end{tikzpicture}
\caption{The rigid six-cycle at left has vertex colors outside and
forced edge colors inside. In the mixed square at center, $e,b$
are fresh positions and both old arms have color $a$. An arm can
have extra vertices. At right the dashed steps all require the same
fresh color. The two old arms at $e$ are forced, leaving one fresh--old
pair and a closing fresh step for $h=3$. Repeating that pair $h-2$
times in total gives the general mixed $2h$-cycle.}\label{fig:cycles}
\end{figure}
\subsection{Fresh-palette charges}
The next count also applies to the bounded-codegree completion in Section~\ref{sec:berge}. A
bichromatic cycle using both disjoint palettes must alternate between one old and one fresh color. Let $q\ge1$ be the common fresh palette size. At a blank root the four
types of charge in~\eqref{eq:charge} with $\omega=2$ have bounds
\begin{equation}\label{eq:fresh}
 \begin{gathered}
     I=4r\dbl/q,\qquad U=4\Ksq\delta D/q,\\
     A_h=2^{2h}\binom r2 m_0\bigl((r-1)\dbl/q\bigr)^{2h-2}
        \quad(h\ge2),\\
     B_h=2^h\binom r2 m_0(r-1)^{2h-2}D\dbl^{h-2}/q^{h-1}
        \quad(h\ge3).
 \end{gathered}
\end{equation}
Here $I$ counts incident equalities, $U$ mixed squares, $A_h$ all-fresh cycles and $B_h$ longer
mixed cycles. An incident pair has equality probability $1/q$ and there are at most $r\dbl$
neighbors. In a mixed square only the two blank colors must agree, and Lemma~\ref{lem:squares}
bounds its multiplicity by $\Ksq\delta D$. For an all-fresh $2h$-cycle, choose the unordered
junction pair in the root and orient it by a fixed order. Grow $2h-2$ steps with at most
$(r-1)\dbl$ choices per step and close through the two fixed vertices in at most $m_0$ ways. The
probability of alternation is at most $q^{-(2h-2)}$. For a mixed cycle choose the old color at
the head in at most $D$ ways. It forces the old edge at both ends. Choose the exits on those
edges, then $h-2$ fresh--old pairs at cost $(r-1)^2\dbl$ each, and close with a fresh edge
through two specified vertices. All $h$ blanks must agree. Weighting by $2^{2h}$ or $2^h$,
respectively, yields~\eqref{eq:fresh}.

\begin{proof}[Proof of Theorem~\ref{thm:total}]
For nonempty $R_0$ color its edges independently from a uniform fresh palette, disjoint from all
old vertex and edge colors, of size
\[
 q=\lceil64\max\{\dbl ,4\delta D,\sqrt{D\dbl }\}\rceil
                   \le64\sqrt{\delta}\,D+1
\]
since $\delta<1/16$. With $r=2$ in~\eqref{eq:fresh}, the four charges satisfy
\[
 \begin{aligned}
 I&\le 8\dbl/q\le1/8,&
 \sum_{h\ge2} A_h&\le4(2\dbl/q)^2/[1-(2\dbl/q)^2]<1/200,\\
 U&\le16\delta D/q\le1/16,&
 \sum_{h\ge3} B_h&\le8D\dbl/[q^2(1-2\dbl/q)]<1/400 .
 \end{aligned}
\]
Their sum is below $1/2$. The resulting proper total
coloring $\psi$ has no alternating or rigid cycle of length at most
$L$. A cycle using a fresh color cannot be rigid. For empty $R_0$
take $\psi$ to be the old coloring and $q=0$.

To eliminate the remaining cycles, put $c_0=\min(E_0/16,1/64)$
and $c=\lceil c_0D\rceil/D$. Thus $c_0\le c\le1/32$ for large $D$.
Independently keep each edge color of $\psi$ with probability $1-u$
or replace it with a uniform color from a third palette of size $cD$.
Use the deletion digraph on edge subsets in Bernshteyn's Local Cut
Lemma~\cite[Theorem~2.5]{lcl}, following his graph recoloring
argument~\cite{bern}. A subset is good if on its edges the total
coloring is proper and neither type of forbidden cycle occurs. The
vertices keep $\phi$ throughout. Good subsets form an out-closed
random family containing the empty set.

Here is the risk calculation for this application of the lemma.
For each $X=S\cup\{e\}\to S$ introduce one arc per obstruction
through $e$ supported in $X$, as well as one permanently inactive
arc. Activate an obstruction arc when its event occurs. Whenever
$X$ is bad and $S$ is good some such arc is active. With constant
weight $\omega\ge1$, the risk of an arc is the minimum, over
$Z\subseteq S$, of $\omega^{|X\setminus Z|}$ times the conditional
probability of activation given goodness of $Z$ (taken as zero for
null conditioning). For an event on $B\ni e$ take $Z=X\setminus B$.
Its activation is independent of goodness there, so the risk is at
most $\omega^{|B|}$ times its probability. If the sum of risks over
each deletion is at most $\omega-1$, the Local Cut Lemma gives
$\Pr(S\text{ good})\le\omega\Pr(X\text{ good})$ and hence positive
probability of a good full edge set.

Write $y=u\omega/c$ and $z'=(1-u)\omega$. We will have $0<y,z'<1$.
Orient $e$ once. The risks for a single deletion have the following
bounds.
\begin{enumerate}
\item At a fixed root fewer than $2D$ adjacent-edge pairs can newly coincide, with
probability $u^2/(cD)$ each. The risk is at most $2cy^2$. Every new
edge color differs from its endpoints.
\item For all-retained alternating cycles, choosing the other color
at the head forces the entire walk in $\psi$. At most $D$ cycles
over all lengths contain $e$, all of length greater than $L$.
Their total risk is at most $D(z')^L$.
\item At most one rigid cycle in $\psi$ uses $e$, by forced continuation
in both directions. Its all-retained risk is at most $(z')^{L+1}$.
\item An all-new alternating $2h$-cycle through $e$ has at most
$D^{2h-2}$ candidates, since the last edge is fixed. Its probability
is at most $u^{2h}/(cD)^{2h-2}$. The weighted sum over $h\ge2$ is
at most $c^2y^4/(1-y^2)$.
\item In a mixed $2h$-cycle with $e$ retained, its color determines
every retained step from its entrance. Choose $h-1$ new steps
freely and close with the last new edge. With $e$ new, choose the
old color at its head in at most $D$ ways, forcing both neighboring
old edges. Choose $h-2$ more new steps and close by the last one.
Either parity has at most $D^{h-1}$ candidates. For each the
probability is at most $u^h(1-u)^h/(cD)^{h-1}$. Thus the risk for
both parities is at most
\[
              2c\sum_{h\ge2}(yz')^h
                 \le\frac{2cy^2}{1-y}.
\]
\item A proper three-color total cycle containing a new edge is
impossible, since all three colors of a rigid cycle occur at vertices.
Any failure of properness on a bad-to-good deletion is already
witnessed by an incident pair through $e$.
\end{enumerate}
Take $\omega=1+c^2/2$ and $u=c^2/\omega$. Then $y=c$ and
$z'=1-c^2/2$. The sum of the two retained risks is at most
$(D+1)(z')^L\le c^2/4$ as soon as
\[
                       L\ge2c^{-2}\log(4(D+1)/c^2).
\]
The right side is $O_E(\log D)$, so~\eqref{eq:scales} suffices.
Divided by $c^2$, the other nonzero risks sum to at most
\[
               2c+\frac{c^4}{1-c^2}+\frac{2c}{1-c}
                  \le\frac14 \qquad(0<c\le1/32).
\]
The right-hand bound follows by monotonicity at $1/32$. The total
is therefore at most $\omega-1$. The risk bound also verifies~\eqref{eq:charge} for these
independent edge choices, giving the subset induction proof of this instance of the Local Cut
Lemma. The good full coloring uses at most
\[
           (1+E_0/4+64\sqrt\delta+c_0)D+3<(1+E)D
\]
colors for large $D$, since $64\sqrt\delta=4E_0/C_2<E_0/16$ with
$C_2=128\cdot2\cdot3^4$ here. This proves both cycle conditions.
\end{proof}

\section{Berge-acyclic colorings and partial Latin squares}\label{sec:berge}
\subsection{The regular lower bound}
\begin{proof}[Proof of Theorem~\ref{thm:berge}(a)]
Write $n=|V(\cG)|$. For two color classes $A_i,A_j$, consider the incidence graph on their
edges and the vertices they meet. Every simple incidence cycle would
give a Berge cycle, with length two excluded by linearity. Thus the
incidence graph is a forest.
Let $c_{ij}$ be its number of components, zero for the empty union,
and $n_b$ the number of its ground vertices of degree $b$. Setting
$m=|A_i|+|A_j|$ and counting incidences gives
\[
 r m=n_1+2n_2=n_1+n_2+m-c_{ij},\qquad n_2=m-c_{ij}.
\]
At a ground vertex exactly $\bin D2$ color pairs contribute to $n_2$.
Sum the identity over all pairs and use $|E(\cG)|=nD/r$ to obtain
\[
       n\bin D2=(Q-1)nD/r-\sum_{i<j}c_{ij}.
\]
For $D\ge2$ the pairs present at one vertex give a positive last
sum. For $D=1$ the nonempty edge set is a matching. At $r=2$ the
strict bound reads $Q>D$ and adds only a constant to the elementary
degree bound. For $r\ge3$ it gives leading coefficient $r/2$.
\end{proof}
\subsection{Fresh completion with bounded pair codegrees}
Fix the common-palette outcome from Sections~\ref{sec:local} and~\ref{sec:total}. Give the blank
edges independent uniform colors in a palette disjoint from the old one. Use $\omega=2$
in~\eqref{eq:charge}.
\begin{proof}[Proof of Theorem~\ref{thm:berge}(b)]
Take $q=0$ if $R_0=\varnothing$ and otherwise put
\begin{equation}\label{eq:q}
 q=\left\lceil32\max\{r\dbl ,\ \Ksq \delta D,\
                  r(r-1)^3\sqrt{m_0D\dbl }\}\right\rceil .
\end{equation}
For $R_0=\varnothing$ the old coloring already suffices. Otherwise there is no surviving all-old
alternating cycle of length at least four. In~\eqref{eq:fresh} the incident and square charges
satisfy $I,U\le1/8$. The first all-fresh term satisfies
\[
  A_2=8r(r-1)^3m_0\dbl^2/q^2
  \le 8r^2(r-1)^2m_0D\dbl/q^2\le8/32^2.
\]
The ratio $A_{h+1}/A_h=[2(r-1)\dbl/q]^2<1/16^2$, giving $\sum_{h\ge2}A_h<1/64$. For longer mixed cycles,
\[
 B_3=4r(r-1)^5m_0D\dbl/q^2\le4/32^2,\qquad
 \frac{B_{h+1}}{B_h}=\frac{2(r-1)^2\dbl}{q}
       \le\frac{1}{16r(r-1)\sqrt{m_0}}\le\frac1{32}.
\]
Here $\dbl\le D$, and the square-root term in~\eqref{eq:q} controls $B_3$ and the ratio. Hence
$\sum_{h\ge3}B_h<1/200$. The four charges total less than $1/3$, so~\eqref{eq:charge} supplies a
proper completion with all forbidden cycles excluded.

Finally $32r\dbl /D\le32r\delta$, and the second term after scaling is
$32\Ksq \delta$. Both are below $E_0/64$, since $r\le \Ksq <C_r$ and
$\delta=E_0^2/(256C_r^2)$. The third term after scaling is at most
\[
 32r(r-1)^3\sqrt{m_0\delta}
 =\frac{E_0}{64}\,
     \frac{r(r-1)^3\sqrt{m_0}}{(1+m_0)(r+1)^4}
 <\frac{E_0}{64}.
\]
Thus $Q+q\le(r-1+E_0/4+E_0/64)D+2<(r-1+E)D$ for all large $D$.
A linear hypergraph has no length-two Berge cycle. For a Steiner
triple system on $n$ points, substitution of $r=3$ and $D=(n-1)/2$ into parts (a) and (b)
places the minimum strictly above $(3n-5)/4$ for $n\ge7$ and at most $(1+o(1))n$.
\end{proof}

\subsection{Partial edge colorings and Latin arrays}
\begin{proof}[Proof of Theorem~\ref{thm:partial}(b)]
It suffices to take $0<\varepsilon\le1/2$. Use $\gamma=\varepsilon/4$,
$z=\varepsilon/16$ and $\xi=\varepsilon/16$. Use $C_0=r+1$ in $H_*$. Now
$\lambda=1-\xi/2$ at $Q=(r-1)D$. Increase the fixed short-cycle
cutoff as needed, beyond any prescribed constant, until
$H_*\lambda^{g-2}/(1-\lambda)<z/200$. Take $\zeta$ and the deviation
in~\eqref{eq:trajectory} small enough for initial blank degree at
most $\gamma D$. Apply Lemma~\ref{lem:counts} and Section~\ref{sec:local}, using only the cycle
and path tests. The deleted and
initially blank edges at a vertex together number at most
\[
              \gamma D+2zD+402k^2\le\varepsilon D .
\]
The conflicts exclude cycles below $g$, direct deletion covers
$[g,L]$, and the path rule breaks every longer cycle. This argument
only used lists of size $Q$ on the two relevant parities, so it
applies without a common palette.
\end{proof}

\emph{A short proof for graphs.}
For each $D$-element list on a simple graph, adjoin the same $\lfloor\varepsilon D\rfloor$
fresh colors, chosen outside the union of all the original lists. Each enlarged list has
$\lfloor(1+\varepsilon)D\rfloor$ colors. Apply Theorem~\ref{thm:list} with $E=\varepsilon$
and delete the edges colored with a fresh color. Properness costs at most one edge per
fresh color at each vertex, and deleting edges preserves acyclicity. Taking the graph to
be $K_{n,n}$, with $D=n$, proves the array assertion even when the $n$-element lists differ
from cell to cell. The two vertex classes are the rows and the columns. On a bipartite
host of minimum degree at least $(1-D^{-\beta})D$, with $\beta>0$ fixed, use error
$\varepsilon/2$. For large $D$ at least $(1-\varepsilon)D$ entries per row and column remain.

\emph{A common alphabet.}
Let $p$ be the least prime greater than $n$ and start with the addition table of
$\mathbb F_p$. For distinct symbols $a,b$, two steps along the corresponding matchings take
row $x$ first to column $a-x$, then to row $x+b-a$. Translation by $b-a$ has a single orbit,
so the two symbols form a single cycle through all $p$ rows. Restrict to any $n$ rows and
$n$ columns. Removing even one row breaks the unique cycle for each pair. Now keep any $n$
symbols, erasing at most $p-n$ cells in each remaining row and column. The prime number theorem
gives $p-n=o(n)$. This elementary example is related to the prime-order constructions for
complete bipartite graphs in~\cite{amr,bc}.

\section{High-girth packings and logarithmic configurations}\label{sec:design}
\begin{proof}[Proof of Theorem~\ref{thm:partial}(a)]
In the complete model each resource is an $r$-set of ground points and
a host assignment consists of the $\bin qr$ resources of a $q$-set.
In the partite model the ground $r$-graph is $K^r_{q\times n}$ and a
block chooses one point from each class. For $u=q-r$ the two models have
\[
 (N,D)=\left(\bin nr,\bin{n-r}{u}\right)
 \quad\hbox{and}\quad (N,D)=\left(\bin qr n^r,n^u\right),
\]
respectively. In particular $D=\Theta(n^u)$. All resource degrees
are exactly $D$. Two distinct resources together specify at least
$r+1$ points, giving codegree $O(n^{u-1})$ (zero for inconsistent
partite specifications). Two compatible blocks share at most $r-1$
points and span at least $2q-r+1$. Thus they cannot form a size-two
configuration.

Use as conflicts the inclusion-minimal, compatible families of
$i$ blocks spanning at most $iu+r$ points, $2\le i\le g$. Avoidance
is exactly girth greater than $g$ for a packing. One pinned block
leaves at most $(i-1)u$ free points. With $2\le b<i$ pins,
minimality implies that these $b$ blocks span at least $bu+r+1$
points. There are only boundedly many incidence types for fixed
$q,r,g$. Hence the corresponding degrees are $O(D^{i-1})$ and
$O(n^{(i-b)u-1})=O(D^{i-b-1/u})$. We have verified (H1)--(H2)
and (C1)--(C5) with host rank $\binom qr$, conflict rank bound $g$,
all resources targeted, $Q=D$, $\delta_0=0$ and $\beta=1/(2u)$,
including $g=2$ when there are no conflicts.

We may assume $\eta,\gamma\le1$. Choose $\xi<\min(\gamma,\eta)/16$
and $\zeta\le\xi/8$. Before conditioning, use strict bases
$a'/D,\eta'$ in~\eqref{eq:joint}, with
$\tau<a'<1-\xi/2$ and $\xi+\zeta<\eta'<\min(\eta,\gamma/4)$.
To obtain a law supported on dense packings, let $U$ range over
$\lceil N/D\rceil$ blocks of resources balanced to within one in
size. If $N\ge\lfloor D/2\rfloor$, the sizes lie in
$[\lfloor D/2\rfloor,D]$ (when $N>D$, use
$N/\lceil N/D\rceil>D/2$). When $N<\lfloor D/2\rfloor$, take the
single block of size $N$. In particular the single smaller part can occur for $q>2r$. In both
cases every block size is $\Omega(\min(D,N))$,
a positive power of $D$ up to a constant, and there are polynomially
many blocks.

Choose $b=\lfloor D^\epsilon\rfloor$ below the moment order and
$o(\min(D,N))$, for a fixed $\epsilon>0$. For $X=|U\cap\vac(M_R)|$
the mixed estimate with no pins gives
$\EE(X)_b\le(\eta'|U|)^b$. If $X>\gamma|U|$, then for large $D$,
$(X)_b\ge(\gamma|U|/2)^b$. The failure probability per block is
at most $(2\eta'/\gamma)^b$. Union over the partition proves that the
event $\mathcal D$ of covering at least $(1-\gamma)N$ resources has
probability $1-\exp(-\Omega(b))$. Each selected block covers
$\bin qr$ distinct resources. Sample conditionally on $\mathcal D$.
For a nonempty prescription the single factor $1/\Pr(\mathcal D)$
is absorbed, for all large $D$, by the fixed slack from $a'$ to
$1-\xi/2$ or from $\eta'$ to $\eta$. The empty prescription has
probability one. This proves~\eqref{eq:design} and the asserted
deterministic size of every packing in its support.
\end{proof}

\subsection{Logarithmic configurations}
We spell out the overlap requirement for applying the joint moments
to counts. A witness $w=(F_w,H_w)$ specifies blocks present and
resources vacant. Its weight is $p_{\rm des}^{|F_w|}\eta^{|H_w|}$, where
$p_{\rm des}=(1-\xi/2)/D$ and $0<\eta\le1$. When combining witnesses keep
the union of each kind of prescription. Call a record compatible if its prescribed blocks
form a packing of girth greater than $g$ and cover none of its prescribed vacancies.
Every realized record is compatible.

\begin{corollary}[Rooted logarithmic configurations]\label{cor:ext}
At each specified ground vertex or resource fix a family of distinct witnesses, each of size
at most $L_{\rm conf}=\lfloor(\log D)^2\rfloor$. Write $X$ for the number realized in this
family. Use $k=\lceil100(\log D)^3\rceil$ as in~\eqref{eq:scales} and fix $1\le k_0\le k$.
For each compatible record $\mathcal R$ of fewer than $k_0$ distinct witnesses in the family,
let $(P,V)$ be its union and let $W(\mathcal R)$ consist of the unused witnesses whose
addition leaves the record compatible. Suppose that for every such record, including the
empty one,
\begin{equation}\label{eq:ext}
 \sum_{w\in W(\mathcal R)} p_{\rm des}^{|F_w\setminus P|}\eta^{|H_w\setminus V|}\le B.
\end{equation}
Then $\Pr(X\ge k_0+10B)\le10^{-k_0}$ for $B>0$. For any polynomial
number of such families per root, simultaneously at all roots and all
lengths $j\le L_{\rm conf}$ the probability of any excess is at most
$10^{-(\log D)^3}$ for large $D$ whenever $k_0\ge\lceil2(\log D)^3\rceil$.
\end{corollary}
\begin{proof}
The union of $k_0$ witnesses has size at most $k_0L_{\rm conf}\le kL\le D^\theta$.
Expand $(X)_{k_0}$ over ordered tuples of distinct witnesses. An incompatible union has
probability zero. For a compatible tuple apply~\eqref{eq:design} just once to its union.
Its weight factors into the weights of the new prescriptions at each successive extension.
Starting with the empty record, summing over the allowed children of each prefix
by~\eqref{eq:ext} gives $\EE(X)_{k_0}\le B^{k_0}$. At $X\ge k_0+10B$ the falling factorial
is at least $(10B)^{k_0}$. Markov's inequality gives the claimed tail.
The numbers of roots, lengths and families together are $D^{O(1)}$, and
$D^{O(1)}10^{-k_0}\le10^{-(\log D)^3}$ for all large $D$ in the stated range.
\end{proof}

For example, if the sum of completion weights at length $j$ after
each admissible prefix is at most $A\lambda^j$ for
$j_0\le j\le L_{\rm conf}$ and $\lambda<1$, take
$B=A\lambda^{j_0}/(1-\lambda)$ for their union. As a concrete
vacancy statistic at a ground vertex, partition its incident resources
in any fixed order into disjoint groups of $j$ (discard an incomplete
group). If there are $m$ groups, their fully vacant count has the
stated tail with $B=m\eta^j$. This holds simultaneously for every
vertex and $j\le L_{\rm conf}$ without any assumption of independence.
For a general family a subcritical count from an \emph{empty} prefix
controls the first moment. Intersections with earlier witnesses enter
the higher moments in~\eqref{eq:ext}. Even a single block illustrates
the need to specify the deviation scale. Since there are
$ND/\binom qr$ possible blocks, the size guarantee with $0<\gamma<1$
forces some block to have inclusion probability at least
$(1-\gamma)/D$. Its indicator has an order-one upward deviation
with probability of order $1/D$.

\section{Pairwise correspondence barriers}\label{sec:dp}
We use the incident-pair and all-pairs conventions of Section~1. The first example concerns
information lost when only incident fibers are compared. The next two isolate the respective
roles of one endpoint--color resource and of transitive equality in a trace.
\begin{proof}[Proof of Proposition~\ref{prop:cover}]
Give the odd edges of a square the same $Q$-set $A$ and the even edges
the same $Q$-set $B$ disjoint from $A$. Compare this with four mutually
disjoint $Q$-sets. All adjacent equality matchings are empty in both
covers, so the covers are fiberwise isomorphic. In the first example
one can choose the same element on opposite edges of each parity. In
the second every transversal uses four different labels.

For full fibers indexed by $\mathbb Z/Q\mathbb Z$, use the identity on
three successive adjacencies and a translation by $1$ on the fourth.
One turn sends $i$ to $i+1$ in the starting fiber, so the cross-fiber
graph is a single cycle of length $4Q$. Its one component identifies
even distinct entries of a single fiber. Adding the within-fiber clique
edges preserves this collapse.
\end{proof}
On an eight-cycle the two all-pairs conventions can differ. Match the selected entries on all
consecutive same-parity pairs and omit one same-parity diagonal match. Extend the matchings
separately on each pair of fibers. The successive tests all pass, while the omitted diagonal
fails the pairwise test.
\begin{proof}[Proof of Proposition~\ref{prop:star}]
Fix $\alpha>1$ and $0<\nu<1$. On a $D$-star use full common lists of size
$Q=\lceil\alpha D\rceil$ and independently sample assignments with probability $p=d/Q$,
where $d=\lfloor D^\nu\rfloor$. Fix a root spoke.
For one label any three sampled spokes form a triangle of conflicts.
Subdividing its three conflicts into binary factors creates a simple
incidence six-cycle. Conditional on the root assignment being sampled,
the number of other spokes with this label is $\operatorname{Bin}(D-1,p)$.
After pruning cycles of length at most $T\ge6$, its survival probability
unconditionally is at most
\[
 p\{(1-p)^{D-1}+(D-1)p(1-p)^{D-2}\}.
\]
An actual survivor must be sampled and have at most one other sampled spoke of its label,
since two such spokes give the six-cycle through the root. Multiplying the displayed
bound by $Q$ gives $O(d(1+d)e^{-c d})=o(1)$ for some $c>0$, as $(D-1)p\sim d/\alpha$. Extra incidences only add possible reasons for deletion. A star
itself has infinite girth, and the same calculation applies at any
full-degree vertex of a high-girth graph. In the list host one
endpoint--color resource represents the entire star of conflicts.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{prop:tree}]
Use $Q\ge D\ge3$ symbols per edge and designate $0$ on every edge.
Measure edge depth by its lower endpoint in the rooted tree. On each
pair of disjoint edges of the same depth parity match the designated
entries. On opposite-parity pairs and on all incident pairs leave
the designated entries unmatched. For example, order all edges and
use the identity permutation on a matched pair and the translation
by one, in the chosen order, on an unmatched pair. These pairwise
permutations give a proper selection. Along a descending path, any
two same-parity edges are disjoint, and opposite-parity entries do
not match. All $D-1$ children therefore extend every internal prefix, attaining the
maximum possible forward branching in a graph of degree $D$. Two siblings can both match the
same earlier edge while their chosen
entries do not match each other. This violates the transitivity of
global equalities.

For the finite ambient graph, take all reduced words of length at most
$N$ on $D$ involutive letters (no consecutive repeated letter). For
each letter, right multiplication and cancellation pair all words
whose images remain in the ball. Extend this partial involution to a
permutation by fixing the unpaired words. In the graph on all permutations, join $\pi$ to $\pi s$ for each of the $D$
involutions $s$. Starting at the identity reaches precisely the words in those generators.
Thus the identity component is the Cayley graph of the subgroup they generate. They
are distinct nonidentity involutions, and a nonempty reduced word of
length at most $N$ moves the empty word to a word of positive length.
Consequently this Cayley graph is simple, $D$-regular and has girth greater than $N$. Choosing $N$ greater than twice the
required depth plus two supplies the desired tree ball. Extend the
pair matchings arbitrarily elsewhere subject to keeping incident
designated entries unmatched. The construction on the ball is preserved.
\end{proof}

\section{Concluding remarks and finite verification}
The graph list bound leaves the additive $\Delta+2$ question open. In an $r$-uniform linear host
the two-color forest count gives leading coefficient $r/2$ in the regular case, while tracing a
prescribed color through a hyperedge incurs up to $r-1$ exits. These coefficients differ for
$r\ge3$. For correspondences the absence of a global equality relation can destroy the unique
last bridge in a two-blank cycle. Propositions~\ref{prop:cover}--\ref{prop:tree} identify
particular obstructions to transporting the proof.

\subsection*{Finite verification}
Two seven-assignment trees illustrate the role of a shared assignment. Exact enumeration
of $78{,}125$ weighted outcomes on each tree recovers the round marginals. On the tree
with shared vacancies the joint probability of the unpartitioned tests exceeds the product
of their marginals by $138941/39202800$. The finite design examples permit direct enumeration
of events prescribing both blocks and holes.

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Surplus $E$ & $h$ & $g$ & Upper charge sum\\
\midrule
$1$ & 1{,}712 & 1{,}854 & $<0.095$\\
$1/2$ & 1{,}712 & 1{,}854 & $<0.095$\\
$1/4$ & 5{,}258 & 5{,}544 & $<0.095$\\
$1/10$ & 27{,}176 & 27{,}930 & $<0.095$\\
$1/100$ & 2{,}356{,}928 & 2{,}366{,}976 & $<0.095$\\
\bottomrule
\end{tabular}
\end{center}
The table gives sufficient choices of $h$ and $g$ for five surpluses. It uses a
downward-rounded safe density and rational upper bounds on the geometric tails.
The asymptotic degree threshold is chosen after the sampling calendar has been fixed.

\subsection*{Formal verification in Lean 4}
The Lean development proves Theorems~\ref{thm:meta}--\ref{thm:partial}, including the
list and ordinary coloring bounds, the Latin-array specialization and both design models.
For Corollary~\ref{cor:cutoff} it proves the two length cutoffs and identifies the list host
at the girth cutoff with the host having no short conflicts. The same erasure and completion
theorems apply to this host. For Corollary~\ref{cor:ext}, Theorem~\ref{thm:partial}(a)
supplies the packing law. The extension bound~\eqref{eq:ext} is a hypothesis on the
chosen witness families. The formal proof discards incompatible extensions and bounds
the union of the exceptional events over polynomially many roots, lengths and families.

For the correspondence obstructions, the formalization proves Proposition~\ref{prop:cover},
bounds the probability of survival under the actual incidence pruning in
Proposition~\ref{prop:star}, and constructs a connected Cayley graph with exactly $D-1$
alternating forward extensions at every internal prefix in Proposition~\ref{prop:tree}.
The addition-table argument in Section~\ref{sec:berge} gives a separate elementary proof of
the common-alphabet special case.

\Needspace{7\baselineskip}
\subsection*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, posed the matching and coloring
problems, directed the proof strategy, and take responsibility for the content of the paper. AI
assistants (Codex and Antigravity) contributed to proof exploration, verification scripting,
Lean~4 formalization, and manuscript drafting.

\Needspace{10\baselineskip}

{\small
\begin{thebibliography}{99}
\setlength{\itemsep}{5pt plus .4pt}
\setlength{\parsep}{0pt}
\raggedright
\bibitem{amr} N. Alon, C. J. H. McDiarmid and B. A. Reed.
\href{https://doi.org/10.1002/rsa.3240020303}{Acyclic coloring of graphs}.
\emph{Random Structures Algorithms} \textbf{2} (1991), no.~3, 277--288.
\bibitem{asz} N. Alon, B. Sudakov and A. Zaks.
\href{https://doi.org/10.1002/jgt.1010}{Acyclic edge colorings of graphs}.
\emph{J. Graph Theory} \textbf{37} (2001), no.~3, 157--167.
\bibitem{bc} M. Basavaraju and L. S. Chandran.
\href{https://doi.org/10.1016/j.disc.2009.01.014}{A note on acyclic edge coloring of complete
bipartite graphs}. \emph{Discrete Math.} \textbf{309} (2009), no.~13, 4646--4648.
\bibitem{bern} A. Bernshteyn.
\href{https://doi.org/10.1016/j.disc.2016.05.002}{New bounds for the acyclic chromatic index}.
\emph{Discrete Math.} \textbf{339} (2016), no.~10, 2543--2552.
\href{https://arxiv.org/abs/1412.6237}{arXiv:1412.6237}.
\bibitem{lcl} A. Bernshteyn.
\href{https://doi.org/10.1016/j.ejc.2017.03.005}{The Local Cut Lemma}.
\emph{European J. Combin.} \textbf{63} (2017), 95--114.
Preprint \href{https://arxiv.org/abs/1601.05481}{arXiv:1601.05481}.
\bibitem{bk} A. Bernshteyn and A. Kostochka.
\href{https://doi.org/10.17377/mattrudy.2018.21.202}{On differences between DP-coloring and list coloring}.
\emph{Mat. Tr.} \textbf{21} (2018), no.~2, 61--71.
\href{https://arxiv.org/abs/1705.04883}{arXiv:1705.04883}.
\bibitem{bfps} R. Bissacot, R. Fern\'andez, A. Procacci and B. Scoppola.
\href{https://doi.org/10.1017/S0963548311000253}{An improvement of the Lov\'asz local lemma via
cluster expansion}. \emph{Combin. Probab. Comput.} \textbf{20} (2011), no.~5, 709--719.
\bibitem{bw} T. Bohman and L. Warnke.
\href{https://doi.org/10.1112/jlms.12242}{Large girth approximate Steiner triple systems}.
\emph{J. Lond. Math. Soc.} \textbf{100} (2019), no.~3, 895--913.
\bibitem{bonamy} M. Bonamy, M. Delcourt, R. Lang and L. Postle.
\href{https://doi.org/10.1016/j.jctb.2023.10.010}{Edge-colouring graphs with local list sizes}.
\emph{J. Combin. Theory Ser. B} \textbf{165} (2024), 68--96.
\href{https://arxiv.org/abs/2007.14944}{arXiv:2007.14944}.
\bibitem{cprw} X. S. Cai, G. Perarnau, B. Reed and A. B. Watts.
\href{https://doi.org/10.1002/rsa.20695}{Acyclic edge colourings of graphs with large girth}.
\emph{Random Structures Algorithms} \textbf{50} (2017), no.~4, 511--533.
\href{https://arxiv.org/abs/1411.3047}{arXiv:1411.3047}.
\bibitem{dllp} M. Delcourt, L. Li and L. Postle.
\href{https://math.gatech.edu/seminars-colloquia/series/graph-theory-seminar/lina-li-20231017}
{The Acyclic Edge Coloring Conjecture holds asymptotically}.
Seminar announcement, talk by L. Li, Georgia Institute of Technology,
17 October 2023.
\bibitem{dp} M. Delcourt and L. Postle.
\href{https://doi.org/10.1112/jlms.70660}{Finding an almost perfect matching in a hypergraph
avoiding forbidden submatchings}.
\emph{J. London Math. Soc.} \textbf{114} (2026), no.~2, e70660.
\href{https://arxiv.org/abs/2204.08981}{arXiv:2204.08981}.
\bibitem{designexist} M. Delcourt and L. Postle.
\href{https://arxiv.org/abs/2402.17856}{Proof of the High Girth Existence Conjecture via Refined
Absorption}.
Preprint, arXiv:2402.17856 (2024).
\bibitem{dvorak} Z. Dvo\v{r}\'ak and L. Postle.
\href{https://doi.org/10.1016/j.jctb.2017.09.001}{Correspondence coloring and its application to
list-coloring planar graphs without cycles of lengths 4 to 8}.
\emph{J. Combin. Theory Ser. B} \textbf{129} (2018), 38--54.
\href{https://arxiv.org/abs/1508.03437}{arXiv:1508.03437}.
\bibitem{ep} L. Esperet and A. Parreau.
\href{https://doi.org/10.1016/j.ejc.2013.02.007}{Acyclic edge-coloring using entropy compression}.
\emph{European J. Combin.} \textbf{34} (2013), no.~6, 1019--1027.
\bibitem{fiam} J. Fiam\v{c}\'{i}k.
\href{https://dml.cz/handle/10338.dmlcz/136170}{The acyclic chromatic class of a graph} (in Russian).
\emph{Math. Slovaca} \textbf{28} (1978), no.~2, 139--145.
\bibitem{flp} P. M. S. Fialho, B. N. B. de Lima and A. Procacci.
\href{https://doi.org/10.1016/j.disc.2020.112037}{A new bound on the acyclic edge chromatic number}.
\emph{Discrete Math.} \textbf{343} (2020), no.~11, article 112037.
\bibitem{gkpt} I. Giotis, L. Kirousis, K. I. Psaromiligkos and D. M. Thilikos.
\href{https://doi.org/10.1016/j.tcs.2016.12.011}{Acyclic edge coloring through the Lov\'asz Local Lemma}.
\emph{Theoret. Comput. Sci.} \textbf{665} (2017), 40--50.
\bibitem{gjkkl} S. Glock, F. Joos, J. Kim, M. K\"uhn and L. Lichev.
\href{https://doi.org/10.1112/jlms.12899}{Conflict-free hypergraph matchings}.
\emph{J. London Math. Soc.} \textbf{109} (2024), no.~5, e12899.
\href{https://arxiv.org/abs/2205.05564}{arXiv:2205.05564}.
\bibitem{gklo} S. Glock, D. K\"uhn, A. Lo and D. Osthus.
\href{https://doi.org/10.1007/s00493-019-4084-2}{On a conjecture of Erd\H{o}s on locally sparse
Steiner triple systems}.
\emph{Combinatorica} \textbf{40} (2020), no.~3, 363--403.
\bibitem{jms} F. Joos, D. Mubayi and Z. Smith.
\href{https://doi.org/10.1017/S0963548325100291}{Conflict-free hypergraph matchings and coverings}.
\emph{Combin. Probab. Comput.} \textbf{35} (2026), no.~2, 230--254.
\href{https://arxiv.org/abs/2407.18144}{arXiv:2407.18144}.
\bibitem{kahn} J. Kahn.
\href{https://doi.org/10.1006/jcta.1996.0001}{Asymptotically good list-colorings}.
\emph{J. Combin. Theory Ser. A} \textbf{73} (1996), no.~1, 1--59.
\bibitem{kls} L. Kirousis, J. Livieratos and A. Singh.
An improvement on the bound for the acyclic chromatic index.
\href{https://arxiv.org/abs/2602.14859}{arXiv:2602.14859} (2026).
\bibitem{ksss} M. Kwan, A. Sah, M. Sawhney and M. Simkin.
\href{https://doi.org/10.4007/annals.2024.200.3.4}{High-girth Steiner triple systems}.
\emph{Ann. of Math.} \textbf{200} (2024), no.~3, 1059--1156.
\href{https://arxiv.org/abs/2201.04554}{arXiv:2201.04554}.
\bibitem{lsm} X. Li, W. Song and L. Miao.
\href{https://doi.org/10.61091/ars162-01}{Acyclic total coloring of graphs with large girths}.
\emph{Ars Combin.} \textbf{162} (2025), 3--12.
\bibitem{mt} R. A. Moser and G. Tardos.
\href{https://doi.org/10.1145/1667053.1667060}{A constructive proof of the general Lov\'asz local lemma}.
\emph{J. ACM} \textbf{57} (2010), no.~2, article 11, 1--15.
\bibitem{pw} Q. Peng and P. Wu.
\href{https://doi.org/10.5281/zenodo.25002252}{The asymptotic acyclic edge coloring conjecture}.
Zenodo (2026).
\bibitem{prejoint} Q. Peng and P. Wu.
\href{https://doi.org/10.5281/zenodo.25000372}{Joint estimates for conflict-free matchings}.
Zenodo (2026).
\bibitem{prelist} Q. Peng and P. Wu.
\href{https://doi.org/10.5281/zenodo.25001269}{The asymptotic list acyclic edge coloring
conjecture}. Zenodo (2026).
\bibitem{sw} X.-Y. Sun and J.-L. Wu.
\href{https://doi.org/10.1007/s10114-011-8640-y}{Acyclic total colorings of planar graphs
without $l$ cycles}.
\emph{Acta Math. Sin. (Engl. Ser.)} \textbf{27} (2011), no.~7, 1315--1322.
\bibitem{tal} M. Talagrand.
\href{https://doi.org/10.1007/BF02699376}{Concentration of measure and isoperimetric
inequalities in product spaces}.
\emph{Publ. Math. IH\'ES} \textbf{81} (1995), 73--205.
\bibitem{uyar} A. Uyar.
\href{https://doi.org/10.5281/zenodo.24852121}{Formal counterexamples to proof steps in acyclic
edge coloring and a codegree-dependent list-coloring bound}.
Zenodo (2026).
\end{thebibliography}}
\end{document}